\documentclass[letterpaper,11pt,oneside,reqno]{article}

\usepackage[pdftex,backref=page,pdfusetitle,colorlinks=true,linkcolor=blue,citecolor=red]{hyperref}
\usepackage[alphabetic,nobysame]{amsrefs}

\usepackage{amsmath,amssymb,amsthm,amsfonts,mathtools}
\usepackage{graphicx,color}
\usepackage{upgreek}
\usepackage[mathscr]{euscript}

\allowdisplaybreaks
\numberwithin{equation}{section}

\usepackage{array}
\usepackage{cleveref}
\usepackage{aliascnt}
\usepackage{enumerate}

\usepackage[DIV=12]{typearea}

\newcommand{\ssp}{\hspace{1pt}}
\newcommand{\Sign}{\mathsf{Sign}}
\newcommand{\F}{\mathsf{F}}
\newcommand{\pf}{\operatorname{Pf}}

\newtheorem{proposition}{Proposition}[section]
\newaliascnt{lemma}{proposition}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{Lemma}{Lemmas}\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{corollary}{proposition}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{Corollary}{Corollaries}\Crefname{corollary}{Corollary}{Corollaries}
\newaliascnt{theorem}{proposition}
\newtheorem{theorem}[theorem]{Theorem}
\aliascntresetthe{theorem}
\crefname{theorem}{Theorem}{Theorems}\Crefname{theorem}{Theorem}{Theorems}
\theoremstyle{definition}
\newaliascnt{definition}{proposition}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{Definition}{Definitions}\Crefname{definition}{Definition}{Definitions}
\newaliascnt{remark}{proposition}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{Remark}{Remarks}\Crefname{remark}{Remark}{Remarks}

\begin{document}
\title{A Pfaffian Littlewood identity for inhomogeneous spin Hall--Littlewood functions}

\author{Leonid Petrov}
\date{}
\maketitle

\begin{abstract}
	We prove a Pfaffian Littlewood identity for the
	inhomogeneous spin Hall--Littlewood functions with
	arbitrary column parameters $s_x$, valid for every
	number of variables $u_i$. Besides $s_x$, $x\ge1$, its
	parameters are the Rogers--Szeg\H{o} parameter of
	Warnaar's identity and three parameters of the column
	$0$, including $s_0$. The identity contains Gavrilova's
	refined Littlewood identity and both identities of
	Fischer and Gangl, with all their refinement
	parameters, and hence the Littlewood identity of
	Fischer and H\"ongesberg for modified Robbins
	polynomials. When all columns carry weights
	of the same form, the Pfaffian does not depend on the
	column parameters.
	The proof is an induction on the number of
	variables by polynomial interpolation in $s_0$; the
	leading coefficient is fixed by a shift of the whole
	sequence of columns. We also prove an analytic version,
	assuming that the factors
	$(u_i-s_x)/(1-s_xu_i)$ contract uniformly for
	large~$x$.
	Finally, we express the sum over signatures with
	bounded parts, taken with independent boundary
	parameters at the first and the last column, as a sum
	over subsets of the variables. Each term is a product
	of two Pfaffians and an explicit prefactor.
\end{abstract}

\section{Introduction}
\label{sec:intro}

\subsection{Overview}
\label{sub:overview}

Littlewood identities for the Hall--Littlewood
polynomials $P_\lambda(u;q)$ are closed-form summations
over all partitions, or over partitions with restricted
multiplicities. Three classical identities
\cite[Ch.~III, \S5, Ex.~1, 3, 4]{Macdonald1995} and
Kawanaka's identity \cite{Kawanaka1991subfield},
\cite[(1.21)]{Kawanaka1999qseries} are the cases $\zeta=0,1,q$
and $\zeta=-q^{1/2}$ of Warnaar's identity
\cite[Cor.~1.1]{Warnaar2006RogersSzego}
\begin{equation}
	\label{eq:warnaar}
	\sum_\lambda P_\lambda(u_1,\ldots,u_N;q)\prod_{x\ge1}h_{m_x(\lambda)}(-\zeta)
	=\prod_{i=1}^N\frac{1-\zeta u_i}{1-u_i}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{1-u_iu_j},
\end{equation}
where $m_x(\lambda)$ is the multiplicity of the part $x$,
and
\begin{equation}
	\label{eq:RS}
	h_m(z)=\sum_{r=0}^m\frac{(q;q)_m}{(q;q)_r\ssp(q;q)_{m-r}}\ssp z^r
\end{equation}
are the Rogers--Szeg\H{o} polynomials; see
\Cref{sub:notation} for the $q$-Pochhammer symbols.

At $\zeta=1$, the sum is over partitions with even
multiplicities, since $h_m(-1)=0$ for odd $m$ by the
symmetry $r\mapsto m-r$. For this case and even $N$, a
Pfaffian identity in which the zero parts also carry
weights was conjectured in
\cite[Conj.~2]{betea2016refined} and proved in
\cite[\S2.4]{betea2015refined}. Its right side
is, up to normalization, the partition function of the
six vertex model for off-diagonally symmetric alternating
sign matrices \cite[Thm.~10]{kuperberg2002symmetry}. A
refinement with one parameter, which contains both this
identity and the case $\zeta=1$ of \eqref{eq:warnaar},
was conjectured by Warnaar and proved in
\cite[Thm.~7]{betea2015refined} by the method of Izergin
and Korepin applied to the sum itself, and in
\cite[Thm.~5]{wheeler2015refined} with deformed bosons
and the Yang--Baxter equation. The Macdonald analogue of
this refinement was conjectured in
\cite[Conj.~1]{betea2015refined} and proved in
\cite[Cor.~6.34]{Rains2018quadratic}; see also
\cite[\S6.3]{RainsWarnaar2021bounded}. For Kawanaka's
identity, the Macdonald analogue was conjectured in
\cite{Kawanaka1999qseries} and proved in
\cite[Thm.~1.3]{LangerSchlosserWarnaar2009}.

\medskip

The spin Hall--Littlewood functions $\F_\lambda$, indexed
by signatures $\lambda_1\ge\cdots\ge\lambda_N\ge0$,
are symmetric rational functions of $u_1,\ldots,u_N$
depending on $q$ and on column parameters
$s_0,s_1,\ldots$ (the column $x$ stands for the parts
equal to $x$). They were studied as symmetric functions
in \cite{Borodin2014vertex} for equal column
parameters, and introduced in
\cite{BorodinPetrov2016inhom} for arbitrary ones. They are partition functions of the
higher spin six vertex model, reduce to the
Hall--Littlewood polynomials at $s_x=0$ up to
normalization, and satisfy
Cauchy identities and Pieri rules
\cite[\S4]{Borodin2014vertex},
\cite[\S4.4]{BorodinPetrov2016inhom}.

A refined Cauchy identity for the functions $\F_\lambda$
is \cite[Thm.~1.2]{petrov2020refined}: the refinement
parameter enters the weights of the column $0$, and the
right side is an explicit product times a determinant,
which depends on the column parameters only through
$s_0$. Gavrilova's identity \cite{gavrilova2021refined}
lifts the refined Littlewood identity for even
multiplicities to the spin level. Its right side is a
Pfaffian, and the refinement parameter again enters the
weights of the column $0$.

Two identities over all signatures, valid for every
number of variables, were stated in
\cite[\S8]{FischerHongesberg2025Robbins}, the second one
as a conjecture, and are proved in
\cite{FischerGangl2026SpinHallLittlewood}. The first is a
product identity with weights $(-s_x;q)_m/(q;q)_m$ of the
multiplicity $m$ in all columns. The second is a Pfaffian
identity with weights
$(-s_x;q^{1/2})_m/(q^{1/2};q^{1/2})_m$ in the columns
$x\ge1$ and with weights in the column $0$ depending on
$s_0$ and one more parameter. At $s_x=-q^{-1}$, the first
identity becomes \cite[(1.4)]{Fischer2024Bounded} after a
change of variables. The second one contains the
Littlewood identity
\cite[Thm.~1.1]{FischerHongesberg2025Robbins} for modified
Robbins polynomials.

The modified Robbins polynomials depend on three
parameters; we set the first two to $1$ and denote the
third by $w$. For strictly increasing indices, they
are generating functions of the down-arrowed monotone
triangles of Fischer and Schreier-Aigner
\cite[Thm.~3.5]{FischerHongesberg2025Robbins}, which
generalize alternating sign matrices; the index is the
bottom row of the triangle. At $w=-2$, the sum of
these polynomials over all strictly increasing bottom
rows with nonnegative entries is the product
$\prod_i(1-y_i)^{-1}$ in their variables $y_i$, which is
\cite[(1.6)]{TW_ASEP1} for the symmetric exclusion
process. Also at $w=-2$,
\cite[Thms.~4.1 and~6.2]{Rimanyi2026Degeneracy}
give two refined Pfaffian Littlewood identities. They are
stated for stable Segre--Schwartz--MacPherson functions,
which equal these polynomials up to a change of variables
and one-variable factors
\cite[(20)]{Rimanyi2026Degeneracy}. The first refinement
is by the number of pairs $\{2k,2k+1\}$, $k\ge0$, that
contain exactly one entry of the bottom row, and the
second is by the number of even entries minus the number
of odd ones. At $w=-1$,
\cite[Thm.~2]{FischerHongesberg2026Bounded} expresses the
sum over strictly increasing bottom rows with bounded
nonnegative entries as the product of the unbounded sum,
an explicit factor, and a Pfaffian whose entries depend
on all variables. An earlier bounded identity, for a
different family with one parameter and with a single
determinant on the right side, is
\cite[(1.8)]{Fischer2024Bounded}.

The stable spin Hall--Littlewood functions
\cite{deGierWheeler2016} (in another normalization),
\cite{BorodinWheelerSpinq},
\cite[\S5.2]{BorodinKorotkikh2021inhom} are
$\F_\lambda/(q;q)_{m_0(\lambda)}$ at $s_0=0$; see
\cite[(3.7)]{BufetovMucciconiPetrov2018} for equal $s_x$,
$x\ge1$, and \cite[\S5.2]{BorodinKorotkikh2021inhom} in
general. In the homogeneous case,
\cite[Thm.~1.1]{chen2021stable} (in the second version,
of 2026) is a two-parameter skew Littlewood identity with
different weights for even and odd part sizes. At
$s_x=0$, these are the weights of
\cite[Thm.~1.1]{Warnaar2006RogersSzego}. This skew
identity is proved by identities which are local in the
columns. The same paper constructs a half-space version
of the Yang--Baxter field of \cite{BufetovPetrovYB2017},
for the stable functions as in
\cite[\S7.2]{BufetovMucciconiPetrov2018}. The first
version of \cite{chen2021stable}, of 2021, contains the
case of even multiplicities of the two-parameter
identity and, in Thm.~3.10, the case $s_0=0$, $s_x=s$,
$x\ge1$, of Gavrilova's identity.

For arbitrary column parameters in the stable case
($s_0=0$),
\cite[Thm.~5.3]{GavrilovaKorotkikh2026Reflection} proves
a two-parameter skew Littlewood identity by reflection
equations. The non-skew identity and its counterpart for
the inhomogeneous spin $q$-Whittaker functions
\cite{BorodinKorotkikh2021inhom},
\cite{korotkikh2024representation} are
\cite[Thms.~C and~D]{GavrilovaKorotkikh2026Reflection};
it is noted there that the approach of
\cite{chen2021stable} extends to Theorem~C.

\medskip

Littlewood identities normalize measures on partitions
related to stochastic systems in a half space. Examples
are the half-space Macdonald processes
\cite{barraquand2018stochastic},
\cite{BarraquandBorodinCorwin2020halfspace}, whose
Hall--Littlewood case is matched in
\cite{barraquand2018stochastic} with the six vertex model
in a half-quadrant, and the half-space
Hall--Littlewood measure of \cite{He2024boundary}. The
weights of the latter are those of Warnaar's
two-parameter identity
\cite[Thm.~1.1]{Warnaar2006RogersSzego} with
the parameters $-\nu t$ and $\nu^{-1}$, where $t,\nu$ are
the boundary parameters of the half-space stochastic six
vertex model in \cite{He2024boundary}. For $\nu=1$, this
measure is normalized by \eqref{eq:warnaar} with
$\zeta=t$. See also \cite{HeWheeler2025freeboundary}.

The partition function of the six vertex model on a
triangle with general reflecting boundary weights is a
Pfaffian \cite[Thm.~1.5]{GarbaliDeGierMeadWheeler2023},
\cite[Thm.~5.7]{BehrendFischerKoutschan2023DSASM}. The
right side of the Littlewood identity for modified
Robbins polynomials is, up to an explicit product, such a
partition function
\cite[Thm.~1.3]{FischerHongesberg2025Robbins}.

\medskip

In this paper, we prove a Pfaffian identity for the
functions $\F_\lambda$ (\Cref{thm:four}). It contains the
identities of \cite{gavrilova2021refined} and of
\cite{FischerGangl2026SpinHallLittlewood}, with all their
parameters. The weights of the columns $x\ge1$ are, up to
a factor and a change of variable, continuous
$q$-ultraspherical polynomials in the Rogers--Szeg\H{o}
parameter $\zeta$. The weights of the column $0$ satisfy
a deformation of their recurrence, with two parameters
$\delta,\varepsilon$ which make the weights of
multiplicities $1$ and $2$ arbitrary. The right side
depends on the column parameters only through
$s_0$.

For $s_0=0$, $s_x=s$ for all $x\ge1$, and
$\delta=\varepsilon=0$, the identity is the non-skew case
of \cite[(2.28)]{chen2021stable} (second version), where
their parameters $(t,\zeta)$ are our $(\zeta,1)$; it is
stated there for $0<q<1$, $-1<s\le0$, $0<u_i<1$ and, in
our notation, $0\le\zeta\le1$.

More generally, for $s_0=\delta=\varepsilon=0$ and
arbitrary $s_x$, $x\ge1$, the analytic version of
\Cref{thm:four} (\Cref{cor:analytic}) agrees with a case
of \cite[Cor.~5.4]{GavrilovaKorotkikh2026Reflection}
under their assumptions; see \Cref{sub:analytic-intro}.

The new feature of \Cref{thm:four} relative to the
two-parameter stable identities is the column~$0$ with
$s_0\ne0$ and its additional weights; the product on the
right side is then replaced by a Pfaffian. On the other
hand, \Cref{thm:four} is not skew, and its columns
$x\ge1$ carry the same weights for even and odd $x$. The
identities of \cite{chen2021stable} and
\cite{GavrilovaKorotkikh2026Reflection} are skew, and
their second parameter distinguishes even and odd part
sizes. The general case of \Cref{thm:four} follows from
the case $s_0=\delta=\varepsilon=0$ by the finite
identity \eqref{eq:column-split}, whose proof in
\Cref{sub:second-proof} uses no sums over signatures.

Our proof starts from the symmetrization formula for
$\F_\lambda$ and uses none
of the identities above. In \Cref{cor:analytic}, we
require contraction of the factors $(u_i-s_x)/(1-s_xu_i)$
only on the tail of the sequence $(s_x)$, which need not
be bounded. In
\cite[Assumption~5.2]{GavrilovaKorotkikh2026Reflection},
the contraction is required in all columns $x\ge1$; it is
remarked there that the assumption is stronger than
needed for their identity.

We also sum over signatures with parts between $0$
and $k$, with independent pairs of parameters at the
columns $0$ and $k$ (\Cref{thm:bounded}). The result is a
sum over the subsets of the variables. Each subset
contributes a product of the closed forms of two
unbounded sums, one in the
variables of the subset and the other in the inverses of
the remaining variables, times an explicit factor. When
all $s_x$ and all four of these parameters are $0$, this
is the bounded form of \eqref{eq:warnaar} due to Warnaar
\cite[Prop.~1.1]{Warnaar2006RogersSzego}; see also
\cite[Thm.~4.8]{RainsWarnaar2021bounded}. Its case
$\zeta=0$ is due to Macdonald
\cite[Ch.~III, \S5, Ex.~5]{Macdonald1995}. With weights
of the same form in all columns, the bounded sum is
symmetric in $s_0,\ldots,s_k$
(\Cref{cor:bounded-uniform}).
For modified Robbins polynomials, the bounded identity
with these weights gives the subset formula
\cite[Thm.~4]{FischerHongesberg2026Bounded} with the
kernel $1+xy+wx$ (\Cref{rem:bounded-robbins}). The
formula is stated there for a class of rational kernels
and for sums over strictly increasing exponents. At
$w=-1$ and $k\ge N-1$, we get the first identity of
\cite[Thm.~5]{FischerHongesberg2026Bounded}.

\subsection{Main result}
\label{sub:main-result}

Let
\begin{equation}
	\label{eq:Sign}
	\Sign_N=\{\lambda\in\mathbb Z^N\colon\lambda_1\ge\cdots\ge\lambda_N\ge0\},\qquad
	m_x(\lambda)=\#\{i\colon\lambda_i=x\},\qquad
	|\lambda|=\sum_i\lambda_i.
\end{equation}
The elements of $\Sign_N$ are signatures, and the
$\lambda_i$ are their parts. We call $x\ge0$ a column; it
carries the multiplicity $m_x(\lambda)$ and
the column parameter $s_x$. The
inhomogeneous spin Hall--Littlewood functions are
\cite[Thm.~4.14]{BorodinPetrov2016inhom}
\begin{equation}
	\label{eq:F}
	\F_\lambda(u_1,\ldots,u_N)\coloneqq
	\sum_{\sigma\in\mathfrak{S}_N}\sigma\Biggl(\,
	\prod_{1\le i<j\le N}\frac{u_i-qu_j}{u_i-u_j}\prod_{i=1}^{N}
	\Bigl(\frac{1-q}{1-s_{\lambda_i}u_i}\prod_{x=0}^{\lambda_i-1}\frac{u_i-s_x}{1-s_xu_i}\Bigr)\Biggr),
\end{equation}
where $\sigma$ permutes the $u_i$. Here the spatial
inhomogeneities of \cite{BorodinPetrov2016inhom}
are equal to $1$, and the column parameters $s_x$ are
arbitrary. We write $u=(u_1,\ldots,u_N)$ for all
variables together, as in $\F_\lambda(u)$. In functions
and factors of one or two variables, $u,v$ denote single
variables. The products $\prod_i$ and $\prod_{i<j}$ are
over $1\le i\le N$ and $1\le i<j\le N$.

In the identities below, each $\F_\lambda$ is multiplied
by a product of weights over all columns. The weight of
the multiplicity $m$ in a column $x\ge1$ is
$H_m(\zeta;s_x)$, where
\begin{equation}
	\label{eq:Hexplicit}
	H_m(\zeta;s)
	\coloneqq \sum_{r=0}^{m}\frac{(-s;q)_r\ssp(-s;q)_{m-r}}{(q;q)_r\ssp(q;q)_{m-r}}\ssp(-\zeta)^{m-r},
	\qquad
	\sum_{m\ge0}H_m(\zeta;s)\ssp z^m=\frac{(-sz;q)_\infty\ssp(s\zeta z;q)_\infty}{(z;q)_\infty\ssp(-\zeta z;q)_\infty}.
\end{equation}
For $\zeta\ne0$, these weights are expressed through
Rogers's continuous $q$-ultraspherical polynomials $C_m$
\cite[\S7.4]{GasperRahman}:
\begin{equation}
	\label{eq:Hultra}
	H_m(\zeta;s)=e^{-\mathbf{i}m\omega}\ssp C_m(\cos\omega;-s\,|\,q),\qquad e^{-2\mathbf{i}\omega}=-\zeta,
\end{equation}
where $\mathbf i=\sqrt{-1}$. At $s=0$, they reduce to the
Rogers--Szeg\H{o} polynomials \eqref{eq:RS}:
$(q;q)_mH_m(\zeta;0)=h_m(-\zeta)$.

The weight of the multiplicity $m$ in the column $0$ is
$d_m/(q;q)_m$, where $d_m=d_m(s_0,\delta,\varepsilon)$
(the dependence on $q,\zeta$ is suppressed) is defined by
$d_0=1$, $d_1=1-\zeta s_0+\delta$ and
\begin{equation}
	\label{eq:drec}
	d_{m+2}=(1-\zeta)(1+s_0q^{m+1})\ssp d_{m+1}+\bigl((\zeta-s_0q^{m+1})(1-\zeta s_0q^m)+\varepsilon q^m\bigr)d_m,\qquad m\ge0.
\end{equation}
Thus $d_1,d_2$ are arbitrary, and
$(\delta,\varepsilon)$ are their affine coordinates:
\begin{equation}
	\label{eq:affine}
	\delta=d_1-(1-\zeta s_0),\qquad
	\varepsilon=d_2-(1-\zeta)(1+qs_0)\ssp d_1-(\zeta-qs_0)(1-\zeta s_0);
\end{equation}
for $\delta=\varepsilon=0$, one has
$d_m=(\zeta s_0;q)_m$. In $\pf_{\chi\le i<j\le N}$, we
take $\chi=1$ for even $N$ and $\chi=0$ for odd $N$. See
\Cref{sub:notation} for the Pfaffian conventions.

The sums over $\Sign_N$ below are infinite, and we
understand them in the following sense.

\begin{definition}[{\cite[\S8]{FischerHongesberg2025Robbins}, \cite{FischerGangl2026SpinHallLittlewood}}]
	\label{def:formal}
	Fix $p\ge1$ and an indeterminate $s$, let $s_x=s$ for
	$x\ge p$, and pass to the variables
	\begin{equation}
		\label{eq:intro-x}
		y_i\coloneqq\frac{u_i-s}{1-su_i},\qquad u_i=\frac{s+y_i}{1+sy_i}.
	\end{equation}
	The formal regime is the power series ring in
	$y_1,\ldots,y_N$ over the field of rational functions
	in $q,s,s_0,\ldots,s_{p-1}$ and all further
	parameters. An identity \emph{in the formal regime} is
	an identity in this ring.
\end{definition}

By \eqref{eq:F}, each $\F_\lambda$ is a power series in
$y_1,\ldots,y_N$ of order at least
$|\lambda|-Np-\binom N2$ (see \eqref{eq:order}), so every
coefficient of the sums below is a finite sum. The
identities hold for every $p\ge1$, and their numerical
meaning is discussed in \Cref{sub:analytic-intro}.

\begin{theorem}
	\label{thm:four}
	Let $N\ge0$. In the formal regime, with
	$q,\zeta,\delta,\varepsilon,s_0,\ldots,s_{p-1},s$
	independent indeterminates,
	\begin{multline}
		\label{eq:four}
		\sum_{\lambda\in\Sign_N}\F_\lambda(u_1,\ldots,u_N)\ \frac{d_{m_0(\lambda)}(s_0,\delta,\varepsilon)}{(q;q)_{m_0(\lambda)}}\prod_{x\ge1}H_{m_x(\lambda)}(\zeta;s_x)
		\\
		=\prod_{i=1}^N\frac1{(1-u_i)(1-s_0u_i)}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{u_i-u_j}\ \pf_{\chi\le i<j\le N}[\mathcal A_{ij}],
	\end{multline}
	where
	\begin{equation}
		\label{eq:Aentries}
		\mathcal A_{0j}=(1-s_0)(1-\zeta u_j)+\delta(1-u_j),\qquad
		\mathcal A_{ij}=\frac{(u_i-u_j)\ssp\mathcal N_{s_0,\delta,\varepsilon}(u_i,u_j)}{(1-u_iu_j)(1-qu_iu_j)}\quad(i\ge1),
	\end{equation}
	with
	\begin{multline}
		\label{eq:Nnum}
		\mathcal N_{s_0,\delta,\varepsilon}(u,v)\coloneqq(1-\zeta u)(1-\zeta v)\bigl((1-q)(1-s_0u)(1-s_0v)+(1-s_0)(q-s_0)(1-uv)\bigr)
		\\
		+\delta(1-s_0)(1-\zeta)(1-uv)(1-quv)+\varepsilon(1-u)(1-v)(1-uv).
	\end{multline}
\end{theorem}

For $N=1$ with $u_1=u$ and for $N=2$ with
$(u_1,u_2)=(u,v)$, the right sides of \eqref{eq:four}
are, respectively,
\begin{equation}
	\label{eq:N12}
	\frac{(1-s_0)(1-\zeta u)+\delta(1-u)}{(1-u)(1-s_0u)}
	\qquad\text{and}\qquad
	\frac{\mathcal N_{s_0,\delta,\varepsilon}(u,v)}{(1-u)(1-v)(1-s_0u)(1-s_0v)(1-uv)},
\end{equation}
so $\delta$ appears already for $N=1$, and $\varepsilon$
for $N=2$.

The column $0$ carries the same weights as the other
columns for
\begin{equation}
	\label{eq:intro-uniform-boundary}
	\delta=s_0-\zeta,\qquad\varepsilon=(s_0-\zeta)(q-\zeta s_0),\qquad d_m=(q;q)_mH_m(\zeta;s_0),
\end{equation}
by \Cref{lem:boundaries}(a), and then the right side of
\eqref{eq:four} simplifies:

\begin{corollary}
	\label{cor:uniform}
	Let $N\ge0$. In the formal regime,
	\begin{equation}
		\label{eq:uniform}
		\sum_{\lambda\in\Sign_N}\F_\lambda(u_1,\ldots,u_N)\prod_{x\ge0}H_{m_x(\lambda)}(\zeta;s_x)
		=\prod_{i=1}^{N}\frac{1}{1-u_i}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{u_i-u_j}\ \pf_{\chi\le i<j\le N}[\mathcal C_{ij}],
	\end{equation}
	where
	\begin{equation}
		\label{eq:Centries}
		\mathcal C_{0j}=1-\zeta,\qquad
		\mathcal C_{ij}=\frac{(u_i-u_j)\ssp Q_\zeta(u_i,u_j)}{(1-u_iu_j)(1-qu_iu_j)}\quad(i\ge1),
	\end{equation}
	and
	\begin{equation}
		\label{eq:Q}
		Q_\zeta(u,v)\coloneqq 1-(1+q)\zeta+\zeta^2-(1-q)\zeta(u+v)+\bigl((1+q)\zeta-q(1+\zeta^2)\bigr)uv.
	\end{equation}
	As a function of $u$, the right side does not depend
	on the column parameters.
\end{corollary}
Three cases of \eqref{eq:uniform} are known, each with a
right side independent of the column parameters: the case
$\zeta=-q^{1/2}$ is
\cite[Cor.~1.3]{FischerGangl2026SpinHallLittlewood}, the
case $\zeta=0$ is
\cite[Thm.~1.1]{FischerGangl2026SpinHallLittlewood}, and
for even $N$ the case $\zeta=1$ is
\cite[Thm.~1.1]{gavrilova2021refined} with the refinement
parameter equal to $1$.

The right side of \eqref{eq:uniform} is, up to an
explicit product, the partition function of the six
vertex model for diagonally symmetric alternating sign
matrices
\cite[Thm.~5.7]{BehrendFischerKoutschan2023DSASM} with
the boundary parameters $\alpha=\beta=1-\zeta$ and
$\gamma\delta=\zeta$ in the notation there. Indeed, the
parameters $q$ and $u_i$ of that paper are $q^{-1/8}$ and
$q^{1/8}u_i^{1/2}$ in our notation. We have
$Q_\zeta(u,v)=(1-\zeta)^2(1-quv)+{(1-q)\zeta(1-u)(1-v)}$,
and scaling the indices $i\ge1$ in \eqref{eq:Centries} by
$(1+u_i)u_i^{-1/2}$ gives the Pfaffian of that paper
times $(-1)^{\lfloor N/2\rfloor}$.

At $s_x=0$ for all $x\ge0$, one has
\cite[\S8.1]{Borodin2014vertex}
\begin{equation}
	\label{eq:F-HL}
	\F_\lambda(u)=\prod_{x\ge0}(q;q)_{m_x(\lambda)}\ssp P_\lambda(u;q),
\end{equation}
and
\eqref{eq:four} with $\delta=\varepsilon=0$ becomes
\eqref{eq:warnaar} by Schur's identity \eqref{eq:schur}.
The identity \eqref{eq:uniform} at $s_x=0$ is different:
its left side is
\begin{equation}
	\label{eq:uniform-HL}
	\sum_{\lambda\in\Sign_N} P_\lambda(u;q)\prod_{x\ge0}h_{m_x(\lambda)}(-\zeta),
\end{equation}
where the multiplicity $m_0(\lambda)$ of the zero parts
also carries a weight. Its case $\zeta=1$ with even~$N$
was conjectured in \cite[Conj.~2]{betea2016refined} and
proved in \cite[\S2.4]{betea2015refined}, and its case
$\zeta=-q^{1/2}$ is
\cite[Cor.~1.4]{FischerGangl2026SpinHallLittlewood},
stated in \cite[\S8]{FischerHongesberg2025Robbins} as a
consequence of a conjecture. The weights in
\eqref{eq:uniform-HL}, including that of the zero parts,
also appear, up to an explicit factor, as integrals of
$P_\lambda(z;q)\prod_i(1+z_i)(1-\zeta z_i)$ against
$q$-analogues of the eigenvalue densities of orthogonal
groups \cite[Thm.~5.2(i),(iii) at $\alpha=-1$,
$\beta=\zeta$]{Venkateswaran2012}.

For general column parameters, \eqref{eq:four} contains
the identities of both \cite{gavrilova2021refined} and
\cite{FischerGangl2026SpinHallLittlewood}. Gavrilova's
identity is the case $\zeta=1$ with even $N$, where
$H_m(1;s)$ vanishes for odd $m$; the Pfaffian identity of
\cite{FischerGangl2026SpinHallLittlewood} is the case
$\zeta=-q^{1/2}$; their product identity is the case
$\zeta=0$ of \eqref{eq:uniform}. In the first two cases,
the refinement parameter of the respective identity runs
over a curve in the $(\delta,\varepsilon)$ plane, and all
its values are obtained. For odd $N$, the case $\zeta=1$
is a companion of Gavrilova's identity, and also follows
from her identity in $N+1$ variables
(\Cref{rem:gav}). The parameter
maps and the comparison of the Pfaffians are in
\Cref{sec:special}.

The identities of \cite{gavrilova2021refined} and
\cite{FischerGangl2026SpinHallLittlewood} are not special
cases of each other: Gavrilova's sum is over even
multiplicities only, whereas in the two identities of
\cite{FischerGangl2026SpinHallLittlewood} the weight of
multiplicity one in a column $x\ge1$ is
$(1+s_x)/(1-q)$ or $(1+s_x)/(1-q^{1/2})$, which is nonzero
for generic $s_x$ and does not depend on the parameters
of the column $0$.

\subsection{Method}
\label{sub:method}

We prove \Cref{thm:four} by induction on the number $N$
of variables, interpolating in the parameter $s_0$ of
the column $0$. After multiplication by
$\prod_i(1-s_0u_i)$, both sides of \eqref{eq:four} are
polynomials in $s_0$ of degree at most $N$. Their
difference is therefore determined by its values at the
$N$ points $s_0=u_1,\ldots,u_N$ and by its coefficient of
$s_0^N$.

The values at $s_0=u_i$ come from the induction. By
symmetry, it suffices to take $s_0=u_N$. In \eqref{eq:F}, a
variable assigned to a positive part carries the factor
$(u-s_0)/(1-s_0u)$, so at $s_0=u_N$ only the terms with $u_N$
in a zero part survive. After multiplication by
$\prod_i(1-s_0u_i)$, removing this zero part gives
$d_1$ times the correspondingly scaled left side for
$u_1,\ldots,u_{N-1}$, with the same columns $x\ge1$ and
with $(s_0,\delta,\varepsilon)$ replaced by
\begin{equation}
	\label{eq:shifted}
	s'_0=qs_0,\qquad \delta'=\frac{\varepsilon+(qs_0-\zeta)\delta}{d_1},\qquad
	\varepsilon'=q\varepsilon.
\end{equation}
By row and column operations on the Pfaffian, the right
side reduces in the same way (\Cref{lem:reduction}).
Hence, by the induction hypothesis, the difference of the
two sides vanishes at $s_0=u_1,\ldots,u_N$. This step
needs a family of column-$0$ weights closed under the
replacement, and the next step needs this family to
contain two special points. We introduce the parameters
$\delta,\varepsilon$ so that the weights
$d_m(s_0,\delta,\varepsilon)/(q;q)_m$ have both
properties.

The coefficient of $s_0^N$ does not involve
$\delta,\varepsilon$ (\Cref{lem:degrees}). Together with
the vanishing at $s_0=u_1,\ldots,u_N$, this shows that
the difference of the two sides does not
depend on $(\delta,\varepsilon)$, so
we may compute it at any point of the
$(\delta,\varepsilon)$ plane, including a point which
depends on $s_0$. We use two such points. At the first,
the column $0$ carries the weights $H_m(\zeta;s_0)$, of
the same form as in the other columns, and
\eqref{eq:four} becomes \eqref{eq:uniform}.
At the second, $d_m=0$ for $m\ge1$, so all parts are
positive, and subtracting $1$ from every part shifts the
sequence of column parameters. Both sides of
\eqref{eq:four} are then
$\prod_i\frac{u_i-s_0}{1-s_0u_i}$ times those of
\eqref{eq:uniform} for $(s_1,s_2,\ldots)$. Comparing the
two points shows that the difference of the two sides of
\eqref{eq:uniform} for $(s_0,s_1,\ldots)$ is this product
times the difference for $(s_1,s_2,\ldots)$.
For the constant sequence
$s_x=s$, the two differences coincide and the factor is
$y_1\cdots y_N$. Since $1-y_1\cdots y_N$ is invertible in
the formal regime, the difference vanishes.
Induction on $p$ then gives \eqref{eq:uniform}, that is,
\eqref{eq:four} at the first point, and hence everywhere.

In \Cref{sub:second-proof}, we give a second proof of
\Cref{thm:four}, in which no infinite sum appears until
the last step. The same interpolation in $s_0$, with the
same nodes, proves a finite identity of rational
functions, the second identity in
\eqref{eq:column-split}. It expresses the right side of
\eqref{eq:four} as a sum over the subsets $T$ of the
variables: the variables outside $T$ are in zero parts
and carry the weight of the column $0$, and the variables
of $T$ enter through the right side of
\eqref{eq:uniform}. For this identity, only the second
special point is needed, since at that point only
the term in which $T$ contains all variables remains, and
it equals the right side of \eqref{eq:four}; neither the shift of the
columns nor the constant sequence is used. Applying the
finite identity to the column $0$, and its case at the
first special point to the columns $1,\ldots,k$ in turn,
expresses the right side of \eqref{eq:four} minus the sum
over the signatures with parts at most $k$ as the finite
sum in \eqref{eq:second-remainder}. Each of its terms
contains, for at least one variable $u_i$, the product of
the factors $(u_i-s_x)/(1-s_xu_i)$ over $0\le x\le k$,
and in the formal regime this product is divisible by
$y_i^{k+1-p}$ for $k\ge p-1$. In the last step, we let
$k\to\infty$ and obtain \eqref{eq:four}.

Two cases of the finite identity are known: $\zeta=0$
with the weights of \eqref{eq:fgprod} in the column~$0$
is \cite[Lemma~4.1]{FischerGangl2026SpinHallLittlewood},
and $\zeta=-q^{1/2}$ with the weights of \eqref{eq:fg} is
\cite[Lemma~5.1, (42)]{FischerGangl2026SpinHallLittlewood},
both after clearing denominators. They are proved there
by interpolation in one of the variables $u_i$, and the
sums over the columns are then obtained by telescoping.
We prove the finite identity for arbitrary
$\zeta,\delta,\varepsilon$.

\medskip

The proofs in \cite{gavrilova2021refined} and
\cite{FischerGangl2026SpinHallLittlewood} interpolate in
the variables $u_i$.
The proof of \cite{gavrilova2021refined} follows
\cite{wheeler2015refined}, \cite{petrov2020refined}: the
sum is a partition function, the Yang--Baxter equation
turns it into a partition function of the six vertex
model with finitely many vertices, and its properties
determine it by Lagrange interpolation in the variables,
as in the method of Izergin and Korepin
\cite{korepin1982calculation}, \cite{Izergin1987}. For the
Hall--Littlewood polynomials at $\zeta=1$, this method is
applied in \cite[\S2]{betea2015refined} to the infinite
sum itself, by means of the branching and Pieri rules.
The method also determines the partition function of the
six vertex model with a reflecting end
\cite{Tsuchiya1998reflecting},
\cite{kuperberg2002symmetry}, with recurrences obtained
by setting a spectral parameter equal, up to
normalization, to an inhomogeneity or its inverse.

In \cite{FischerGangl2026SpinHallLittlewood}, the left
sides satisfy recurrences, and the right sides are shown
to satisfy them by interpolation in the variables $u_i$.
Both of our reductions, the shift of the columns and the
evaluation at $s_0=u_i$, have antecedents there: the
removal of all minimal parts together with a shift of
the columns is
\cite[Prop.~3.1]{FischerGangl2026SpinHallLittlewood},
and the evaluation of their Pfaffian at a variable equal
to $s_0$, which multiplies $s_0$ by $q$ and their
refinement parameter by $q^{1/2}$, is
\cite[Lemma~5.1]{FischerGangl2026SpinHallLittlewood}.
The corresponding evaluation of a sum over subsets at a
variable equal to $s_0$, which also replaces $s_0$ by
$qs_0$, is a step in the proofs of
\cite[Lemmas~4.1 and~5.1]{FischerGangl2026SpinHallLittlewood}.

We exchange the roles of $s_0$ and the variables: we
interpolate in $s_0$, with the variables $u_i$ as the
nodes. For the six vertex model with a reflecting end,
\cite[\S5]{kuperberg2002symmetry} interpolates in an
inhomogeneity, with nodes given, up to normalization, by
the spectral parameters and their inverses. A sum over
subsets is evaluated in
\cite[Lemma~4.2]{GarbaliGaziDeGierMeadWheeler2026} by
interpolation in a boundary parameter, with the variables
among the nodes. As in
\cite{FischerGangl2026SpinHallLittlewood}, we use neither
the Yang--Baxter equation nor a representation as a
partition function. A proof of the Pfaffian identity of
\cite{FischerGangl2026SpinHallLittlewood} based on the
Yang--Baxter equation is mentioned in their concluding
remarks.

\subsection{Analytic version}
\label{sub:analytic-intro}

The identity \eqref{eq:four} also holds as an identity of
convergent series with complex parameters, under a
contraction condition on the tail of the sequence of
column parameters. For $N\ge1$ and an arbitrary complex
sequence $(s_x)_{x\ge0}$, the left side of
\eqref{eq:four} converges absolutely, and \eqref{eq:four}
holds, provided that $(q;q)_N\ne0$, $1-s_xu_i\ne0$ for
all $i,x$, and
\begin{equation}
	\label{eq:intro-limsup}
	\limsup_{x\to\infty}\max_{1\le i\le N}\Bigl|\frac{u_i-s_x}{1-s_xu_i}\Bigr|<1
\end{equation}
(\Cref{cor:analytic}). The parameters
$\zeta,\delta,\varepsilon$ are arbitrary, the sequence
$(s_x)$ need not be bounded, and no contraction condition
is imposed on any finite set of columns. Convergence of
the left side alone does not suffice: for $N=1$,
$s_0=\zeta=\delta=\varepsilon=0$ and $s_x=-1$, $x\ge1$,
the left side of \eqref{eq:four} is $1$ and the right
side is $1/(1-u_1)$.

We compare \Cref{cor:analytic} at
$s_0=\delta=\varepsilon=0$ with
\cite[Cor.~5.4]{GavrilovaKorotkikh2026Reflection}. It is
assumed there that $q^{1/2}$ is transcendental with
$|q^{1/2}|<1$, and that
\cite[Assumption~5.2]{GavrilovaKorotkikh2026Reflection}
holds, which requires in particular $s_x\ne0$ and
$s_x^2\notin q^{-\mathbb Z_{\ge0}}$ for $x\ge1$. Take
their two parameters equal to $-\zeta$ and $1$, their
variables equal to $-u_i$, and their column parameters
$a_j=-s_j$ for $j\ge1$, with any $a_0\ne0$. Their weight
of the multiplicity $m$ in the column $j\ge1$ is then,
for either parity of $j$, the Al-Salam--Chihara
polynomial $h_m(-\zeta,1\mid -s_j)$ in the normalization
of \cite[(5.1)]{GavrilovaKorotkikh2026Reflection}. Each
term of their sum also contains the factor
$\prod_{j\ge1}a_{j-1}^{-\lambda'_j}$, where
$\lambda'_j=\#\{i\colon\lambda_i\ge j\}$. To compare the
left sides, take $b_j=a_j^{-1}$ in
\cite[Prop.~4.9]{GavrilovaKorotkikh2026Reflection}. The
last factor cancels $\prod_{j\ge1}b_{j-1}^{-\lambda'_j}$
there, and the symmetrization gives \eqref{eq:F} divided
by $(q;q)_{m_0(\lambda)}$, with an additional factor
$(s_j^2;q)_m/(q;q)_m$ for each $j\ge1$ of multiplicity
$m=m_j(\lambda)$. This factor times
$h_m(-\zeta,1\mid -s_j)$ is $H_m(\zeta;s_j)$ by
\eqref{eq:Hexplicit}. On the right side, the one-variable
factor becomes $(1-\zeta u_i)/(1-u_i)$, as in
\eqref{eq:warnaar}.

When \eqref{eq:four} holds and its summands are
nonnegative and not all zero, the right side is the
normalizing constant of a probability measure on
$\Sign_N$. For $0<q<1$ and $-1<s_x<1$, the weights
$H_m(\zeta;s_x)$, $m\ge0$, are nonnegative exactly when
$\zeta\le1$. Indeed,
$H_1(\zeta;s_x)={(1+s_x)(1-\zeta)/(1-q)}$ gives
necessity, \eqref{eq:Hexplicit} gives sufficiency for
$\zeta\le0$, and \eqref{eq:H15} for $0\le\zeta\le1$. This
does not determine the sign of $\F_\lambda$.

\subsection{Outline}

In \Cref{sec:prelim}, we collect the order estimate in
the formal regime, the recurrence for $H_m$, the
evaluation of $\F_\lambda$ at $u_N=s_0$ and its shift
property, the transformation of the column-$0$
weights and of the Pfaffian entries under the removal of
a zero part, and the values of these weights and entries
at the two special points of \Cref{sub:method}. In
\Cref{sec:proof}, we prove \Cref{thm:four} and
\Cref{cor:uniform}. In \Cref{sec:special}, we specialize
the parameters and recover the identities of Gavrilova
and of Fischer and Gangl. In \Cref{sec:bounded}, we prove
the bounded identity and give the second proof of
\Cref{thm:four}. In \Cref{sec:analytic}, we prove the
analytic version.

\subsection{Formal verification}
\label{sub:formal}

The results of this paper have been formalized and
checked in the proof assistant Lean~4
\cite{deMouraUllrich2021Lean4} with the library Mathlib
\cite{mathlib2020}: \Cref{thm:four}, \Cref{cor:uniform},
the lemmas of
\Cref{sec:prelim,sec:proof}, the specializations of
\Cref{sec:special}, the bounded identities of
\Cref{sec:bounded}, and the analytic statements of
\Cref{sec:analytic}. In the formalization, the functions
$\F_\lambda$ are the sums over permutations
\eqref{eq:F}. In the formal and bounded identities, the
parameters are independent indeterminates over
$\mathbb Q$, and an identity in the formal regime states
that the coefficients of the sums over the signatures
with parts at most $k$ stabilize, as $k$ grows, to the
coefficients of the right side.

The formal proof of \Cref{thm:four} starts from the
finite identity \eqref{eq:column-split}, proved by the
interpolation of \Cref{sub:second-proof}, and passes to
the limit through the bounded identity \eqref{eq:bounded}
with the additional parameters of the column $k$ at the
point of \Cref{lem:boundaries}(a). The formal proofs of
the analytic statements use the remainder formula
\eqref{eq:second-remainder}. The argument of
\Cref{sec:proof} which derives \Cref{thm:four} from the
two lemmas of that section is not formalized, and in
\Cref{lem:degrees} the statement for the difference
of the two sides is deduced from the identity
\eqref{eq:four}. The comparisons with the literature,
including \Cref{rem:gav}, \Cref{rem:bounded-HL},
\Cref{rem:bounded-det}, and \Cref{rem:bounded-even},
are not part of the formalization. The Lean code is
available at \cite{littlewood_pfaffian_lean_code}.

\subsection{Notation}
\label{sub:notation}

We use the $q$-Pochhammer symbols
\begin{equation}
	\label{eq:qpoch}
	(z;q)_n=\prod_{k=0}^{n-1}(1-zq^k),
\end{equation}
where $n\ge0$; infinite products denote formal power
series via the $q$-binomial theorem.

For a skew array $A=[A_{ij}]$ on an ordered set of $2n$
indices, the Pfaffian is
\begin{equation}
	\label{eq:pf-def}
	\pf A=\sum\operatorname{sgn}(i_1j_1\cdots i_nj_n)\prod_{k=1}^nA_{i_kj_k},
\end{equation}
where the sum is over matchings with $i_k<j_k$ and
$i_1<\cdots<i_n$. The empty Pfaffian is $1$. We set
$A_{ji}=-A_{ij}$ for $i<j$ and $A_{ii}=0$. We have
\begin{equation}
	\label{eq:pf-scale}
	\pf[c_ic_jA_{ij}]=\Bigl(\prod_i c_i\Bigr)\pf A,
\end{equation}
where the product is over the index set. The Pfaffian
does not change when a multiple of row and column $k$ is
added to row and column $i\ne k$, and a permutation of
the indices multiplies it by the sign of the permutation.

\subsection{Acknowledgments}

This work started in September 2026 during the thematic
programme ``Statistical Mechanics and Combinatorics of
Discrete Planar Structures'' at the Erwin Schr\"odinger
International Institute for Mathematics and Physics (ESI),
Vienna. I am grateful to ESI for the support and
hospitality, and to Ilse Fischer, Moritz Gangl, and
Hans H\"ongesberg for helpful discussions. The work was
partially supported by the Simons Foundation Travel
Support for Mathematicians.

\subsection{Provenance of work and AI statement}
\label{sub:ai}

AI models of Anthropic and OpenAI were
used in tandem through Claude Code, ChatGPT, and Codex. 
They found the proofs, wrote the text, and generated the Lean code. The author verified the
paper and understands most of its
statements and proofs.

\section{Preliminaries}
\label{sec:prelim}

In this section, we collect the ingredients of the proof
of \Cref{thm:four}.

\subsection{Formal regime}

We check that $\F_\lambda$ is a power series in
$y_1,\ldots,y_N$, and estimate its order. In the formal
regime (\Cref{def:formal}),
\begin{equation}
	\label{eq:x-diff}
	u_i-u_j=\frac{(1-s^2)(y_i-y_j)}{(1+sy_i)(1+sy_j)},
\end{equation}
and, by \eqref{eq:intro-x}, each term of \eqref{eq:F}
contains the factor
$\prod_i y_{\sigma(i)}^{\max(\lambda_i-p,0)}$. After the
terms are brought to a common denominator, the numerator
is alternating, so it is divisible by
$\prod_{i<j}(y_i-y_j)$. Therefore, $\F_\lambda$ is a
power series whose monomials in $y_1,\ldots,y_N$ have
total degree at least
\begin{equation}
	\label{eq:order}
	\sum_{i=1}^{N}\max(\lambda_i-p,0)-\tbinom N2\ \ge\ |\lambda|-Np-\tbinom N2.
\end{equation}
Thus every coefficient of a
sum $\sum_\lambda c_\lambda\F_\lambda$, with $c_\lambda$
in the field of parameters, is a finite sum. The same
holds for the constant sequence
$s_x=s$, $x\ge0$, with $p=0$ in \eqref{eq:order}.

\subsection{Column weights}

The series
\begin{equation}
	\label{eq:E14}
	E_s(z)=\sum_{r\ge0}\frac{(-s;q)_r}{(q;q)_r}\ssp z^r
	\qquad\text{satisfies}\qquad
	(1-z)E_s(z)=(1+sz)E_s(qz),
\end{equation}
and $\sum_mH_m(\zeta;s)z^m=E_s(z)E_s(-\zeta z)$ by
\eqref{eq:Hexplicit}.

\begin{lemma}\label{lem:Hrec}
	For $m\ge0$, with $H_{-1}=0$,
	\begin{equation}
		\label{eq:H15}
		(1-q^{m+1})\ssp H_{m+1}(\zeta;s) =(1-\zeta)(1+sq^{m})\ssp H_m(\zeta;s)+\zeta(1-s^2q^{m-1})\ssp H_{m-1}(\zeta;s).
	\end{equation}
\end{lemma}
\begin{proof}
	Applying \eqref{eq:E14} to both factors of
	$E_s(z)E_s(-\zeta z)$ gives
	\begin{equation}
		\label{eq:Hfunc}
		(1-z)(1+\zeta z)\sum_mH_m(\zeta;s)\ssp z^m=(1+sz)(1-s\zeta z)\sum_mH_m(\zeta;s)\ssp q^mz^m,
	\end{equation}
	and we obtain \eqref{eq:H15} by comparing the
	coefficients of $z^{m+1}$.
\end{proof}

\subsection{Evaluation at \texorpdfstring{$u_N=s_0$}{u\_N=s\_0} and the column shift}

We write $\F_\lambda(u;\mathbf s)$ to display the
sequence $\mathbf s=(s_0,s_1,\ldots)$ of column
parameters, and $\tau\mathbf s=(s_1,s_2,\ldots)$ for its
shift. Write $\lambda+(1^N)$ for the signature obtained
by adding $1$ to every part.

\begin{lemma}\label{lem:zeropart}
	Let $N\ge1$, $\lambda\in\Sign_N$ and $m=m_0(\lambda)$.
	For $m=0$, $\F_\lambda(u_1,\ldots,u_{N-1},s_0)=0$.
	For $m\ge1$, remove one zero part to obtain
	$\lambda^-\in\Sign_{N-1}$; then
	\begin{equation}
		\label{eq:zeropart}
		\F_\lambda(u_1,\ldots,u_{N-1},s_0)
		= \frac{1-q^m}{1-s_0^2}\prod_{i<N}\frac{1-qs_0u_i}{1-s_0u_i}\ \F_{\lambda^-}(u_1,\ldots,u_{N-1};qs_0,s_1,s_2,\ldots).
	\end{equation}
	Moreover, one has the shift property
	\cite[Cor.~4.15]{BorodinPetrov2016inhom}
	\begin{equation}
		\label{eq:colshift}
		\F_{\lambda+(1^N)}(u;\mathbf s)=\prod_{i=1}^N\frac{u_i-s_0}{1-s_0u_i}\ \F_\lambda(u;\tau\mathbf s).
	\end{equation}
\end{lemma}
\begin{proof}
	In \eqref{eq:F} for $\lambda+(1^N)$, every variable
	carries the factor $(u_i-s_0)/(1-s_0u_i)$, and the
	remaining factors are those of $\lambda$ for the
	sequence $\tau\mathbf s$. This proves
	\eqref{eq:colshift}.

	For \eqref{eq:zeropart}, we group the terms of
	\eqref{eq:F} by the set $Z$ of indices of the variables
	assigned to zero parts, and sum over the orderings of
	these variables using
	\begin{equation}
		\label{eq:q-symmetrizer}
		\sum_{\sigma\in\mathfrak S_m}\sigma\Bigl(\prod_{1\le i<j\le m}\frac{u_i-qu_j}{u_i-u_j}\Bigr)=\frac{(q;q)_m}{(1-q)^m}
	\end{equation}
	\cite[Ch.~III, (1.4)]{Macdonald1995}. The factor of a
	variable $u_i$ assigned to a positive part contains
	$u_i-s_0$, so at $u_N=s_0$ only the terms with
	$Z=Z'\cup\{N\}$ survive. For $m=0$, there are no such
	terms, which proves the vanishing assertion. The removed
	variable $u_N$ contributes
	\begin{equation}
		\label{eq:removed}
		\frac{1-q}{1-s_0^2}\prod_{i\notin Z}\frac{u_i-qs_0}{u_i-s_0}.
	\end{equation}
	To replace the parameter $s_0$ by $qs_0$ in the factors
	of the other variables, we use, for $i\notin Z$ and
	$k\in Z'$,
	\begin{equation}
		\label{eq:zero-part-factorization}
		\frac{u_i-qs_0}{u_i-s_0}\frac{u_i-s_0}{1-s_0u_i}=\frac{1-qs_0u_i}{1-s_0u_i}\frac{u_i-qs_0}{1-qs_0u_i},\qquad
		\frac{1-q}{1-s_0u_k}=\frac{1-qs_0u_k}{1-s_0u_k}\frac{1-q}{1-qs_0u_k}.
	\end{equation}
	The product in \eqref{eq:zeropart} factors out, and the
	remaining sum over $Z'$ is
	$(1-q)^{m-1}/(q;q)_{m-1}$ times the function
	$\F_{\lambda^-}$ in \eqref{eq:zeropart}, because in this
	function the orderings of the variables assigned to zero
	parts contribute $(q;q)_{m-1}/(1-q)^{m-1}$. In
	$\F_\lambda$ they contribute $(q;q)_m/(1-q)^m$, and the
	scalar factors combine to
	\begin{equation}
		\label{eq:scalars}
		\frac{(q;q)_m}{(q;q)_{m-1}(1-q)}\cdot\frac{1-q}{1-s_0^2}=\frac{1-q^m}{1-s_0^2}.
	\end{equation}
	This proves \eqref{eq:zeropart}.
\end{proof}

\subsection{Removing a zero part}

\begin{lemma}\label{lem:dshift}
	Let $s'_0,\delta',\varepsilon'$ be as in
	\eqref{eq:shifted}. For $m\ge0$,
	\begin{equation}
		\label{eq:dshift}
		d_m(s'_0,\delta',\varepsilon')=\frac{d_{m+1}(s_0,\delta,\varepsilon)}{d_1}.
	\end{equation}
	With $\mathcal N_{s_0,\delta,\varepsilon}$ from
	\eqref{eq:Nnum}, put
	\begin{equation}
		\label{eq:hbA}
		\begin{gathered}
			\psi(u)=\frac{1-qs_0u}{u-s_0},\qquad
			b(u)=(1-s_0)(1-\zeta u)+\delta(1-u),\\
			\mathcal A(u,v)=\frac{(u-v)\ssp\mathcal N_{s_0,\delta,\varepsilon}(u,v)}{(1-uv)(1-quv)},
		\end{gathered}
	\end{equation}
	so that $b(u_j)=\mathcal A_{0j}$ and
	$\mathcal A(u_i,u_j)=\mathcal A_{ij}$ in
	\eqref{eq:Aentries}. Let $b'$ and $\mathcal A'$ be the
	functions $b$ and $\mathcal A$ with
	$(s_0,\delta,\varepsilon)$ replaced by
	$(s'_0,\delta',\varepsilon')$. Then
	\begin{align}
		b(s_0)             &=(1-s_0)\ssp d_1,\qquad \mathcal A(u,s_0)=\frac{(1-s_0)\ssp d_1}{\psi(u)}\ssp b'(u),\label{eq:ks1}\\
		\mathcal A'(u,v) &=\psi(u)\psi(v)\mathcal A(u,v)+\psi(u)b(u)b'(v)-\psi(v)b(v)b'(u).\label{eq:ks2}
	\end{align}
\end{lemma}
\begin{proof}
	The recurrence for $d_m(s'_0,\delta',\varepsilon')$ has
	the coefficients of \eqref{eq:drec} with $m$ replaced by
	$m+1$, and the initial values agree since
	\begin{equation}
		\label{eq:dshift-init}
		d_2-(1-\zeta qs_0)\ssp d_1=(qs_0-\zeta)\delta+\varepsilon=\delta'd_1.
	\end{equation}
	The first equality in \eqref{eq:ks1} is
	$b(s_0)=(1-s_0)(1-\zeta s_0+\delta)$. The second
	equality in \eqref{eq:ks1} and the identity
	\eqref{eq:ks2} follow by multiplying by $d_1$,
	clearing denominators and expanding. The right side
	of \eqref{eq:ks2} is $\mathcal A(u,v)$ scaled by
	$\psi$ in both variables, plus a skew-symmetric term
	of rank two.
\end{proof}

\subsection{Two special points}

\begin{lemma}\label{lem:boundaries}
	Let $\mathcal N_{s_0,\delta,\varepsilon}$,
	$\mathcal A_{0j}$ and $Q_\zeta$ be as in \eqref{eq:Nnum},
	\eqref{eq:Aentries} and \eqref{eq:Q}.
	\begin{enumerate}[\rm(a)]
		\item Let $\delta$ and $\varepsilon$ be as in
		\eqref{eq:intro-uniform-boundary}. Then
		$d_m=(q;q)_mH_m(\zeta;s_0)$ for all $m\ge0$, and
		\begin{equation}
			\label{eq:bd-uniform}
			\mathcal N_{s_0,\delta,\varepsilon}(u,v)=(1-s_0u)(1-s_0v)\ssp Q_\zeta(u,v),\qquad
			\mathcal A_{0j}=(1-\zeta)(1-s_0u_j).
		\end{equation}
		\item Let
		\begin{equation}
			\label{eq:bd-zerofree-par}
			\delta=\zeta s_0-1,\qquad\varepsilon=(qs_0-\zeta)(1-\zeta s_0).
		\end{equation}
		Then $d_m=0$ for all $m\ge1$, and
		\begin{equation}
			\label{eq:bd-zerofree}
			\mathcal N_{s_0,\delta,\varepsilon}(u,v)=(u-s_0)(v-s_0)\ssp Q_\zeta(u,v),\qquad
			\mathcal A_{0j}=(1-\zeta)(u_j-s_0).
		\end{equation}
	\end{enumerate}
\end{lemma}
\begin{proof}
	(a) We have $d_1=(1+s_0)(1-\zeta)=(1-q)H_1(\zeta;s_0)$,
	and the coefficient of $d_m$ in \eqref{eq:drec} is
	\begin{equation}
		\label{eq:bd-coef}
		(\zeta-s_0q^{m+1})(1-\zeta s_0q^m)+\varepsilon q^m=\zeta(1-q^{m+1})(1-s_0^2q^m).
	\end{equation}
	Thus, \eqref{eq:drec}
	is \eqref{eq:H15} with $s=s_0$ and $m$ replaced by
	$m+1$, multiplied by $(q;q)_{m+1}$.

	(b) Here $d_1=0$ and
	$d_2=(\zeta-qs_0)(1-\zeta s_0)+\varepsilon=0$.

	The identities \eqref{eq:bd-uniform} and
	\eqref{eq:bd-zerofree} follow by expansion.
\end{proof}

\section{Proof of the main result}
\label{sec:proof}

In this section, we prove \Cref{thm:four} and
\Cref{cor:uniform}.

\subsection{Degree bounds}

Let
\begin{equation}
	\label{eq:rings}
	\Bbbk_0=\mathbb Q(q,\zeta,s,s_1,\ldots,s_{p-1}),\qquad
	\mathbb A=\Bbbk_0[[y_1,\ldots,y_N]].
\end{equation}
Denote by
$\mathcal L_N,\mathcal R_N$ the two sides of
\eqref{eq:four} multiplied by $\prod_i(1-s_0u_i)$, and set
$\Delta_N=\mathcal L_N-\mathcal R_N$. In the Pfaffian of
$\mathcal R_N$, the entries with $i\ge1$ form the bulk
and, for odd $N$, the entries with $i=0$ form the border.

\begin{lemma}\label{lem:degrees}
	We have
	$\Delta_N\in\mathbb A[s_0,\delta,\varepsilon]$, and
	\begin{equation}
		\label{eq:Deltadeg}
		\deg_{s_0}\Delta_N\le N,\qquad
		\deg_{s_0}\bigl(\Delta_N(s_0,\delta,\varepsilon)-\Delta_N(s_0,0,0)\bigr)\le N-1.
	\end{equation}
\end{lemma}
\begin{proof}
	In each summand of $\mathcal L_N$, the multiplication by
	$\prod_i(1-s_0u_i)$ turns the factors of the column~$0$
	in \eqref{eq:F} into $u-s_0$ at positive parts and $1-q$
	at zero parts, and no other factor of $\F_\lambda$
	involves $s_0$. As in the proof of \eqref{eq:order},
	$\prod_i(1-s_0u_i)\ssp\F_\lambda$ is a polynomial in
	$s_0$ with coefficients in $\mathbb A$, of degree at most
	$N-m_0(\lambda)$. Assign weights $1,1,2$ to
	$s_0,\delta,\varepsilon$, respectively. By
	\eqref{eq:drec} and the initial values, $d_m$ is a
	polynomial of weighted degree at most $m$. Every monomial
	of $d_m(s_0,\delta,\varepsilon)-d_m(s_0,0,0)$
	contains $\delta$ or $\varepsilon$, so its degree in
	$s_0$ is at most $m-1$. Thus every summand of
	$\mathcal L_N$ has weighted degree at most $N$. By
	\eqref{eq:order}, every $y$-coefficient of
	$\mathcal L_N$ is a finite sum. This gives the
	assertions for $\mathcal L_N$.

	In $\mathcal R_N$, the entries of the Pfaffian at
	$\delta=\varepsilon=0$ have degrees $2$ (bulk) and
	$1$ (border) in $s_0$, whereas the terms with
	$\delta,\varepsilon$ have degrees at most $1$ (bulk) and
	$0$ (border). Thus, in either parity, the
	Pfaffian has degree at most $N$, and its monomials
	containing $\delta$ or $\varepsilon$ have degree at
	most $N-1$. It remains to show that
	$\mathcal R_N$ has coefficients in $\mathbb A$. Expand
	the Pfaffian in matchings, cancel the factors $1-qu_iu_j$
	against the prefactor, and clear the symmetric
	denominators $1-u_iu_j$ and $1-u_i$, which are units
	of $\mathbb A$. The numerator is alternating in $u$, hence
	divisible by $\prod_{i<j}(u_i-u_j)$. None of these
	operations involves $s_0$, so the degree bounds for the
	Pfaffian hold for $\mathcal R_N$.
\end{proof}

\subsection{Reduction to one fewer variable}

\begin{lemma}\label{lem:reduction}
	Let $N\ge1$. At $s_0=u_N$,
	\begin{equation}
		\label{eq:Lred}
		\mathcal L_N\big|_{s_0=u_N}= d_1\,\mathcal L'_{N-1},
		\qquad
		\mathcal R_N\big|_{s_0=u_N}= d_1\,\mathcal R'_{N-1},
	\end{equation}
	where the primed quantities are those for the
	variables $u_1,\ldots,u_{N-1}$, the same columns
	$x\ge1$, and the parameters \eqref{eq:shifted}
	evaluated at $s_0=u_N$.
\end{lemma}
\begin{proof}
	The substitution of $u_N\in\Bbbk_0[[y_N]]$ for $s_0$ is
	$y$-adically continuous on polynomials of bounded
	degree, so it may be performed termwise in
	$\mathcal L_N$. By \Cref{lem:zeropart}, only the
	signatures $\lambda$ with ${m=m_0(\lambda)\ge1}$ survive,
	and removing a zero part is a bijection of these
	signatures with $\Sign_{N-1}$ which preserves the other
	multiplicities. The prefactor in
	\eqref{eq:zeropart}, after multiplication by
	${\prod_i(1-s_0u_i)}$, is
	$(1-q^m)\prod_{i<N}(1-s'_0u_i)$, and \Cref{lem:dshift}
	gives
	\begin{equation}
		\label{eq:weight-shift}
		(1-q^m)\frac{d_m}{(q;q)_m}=d_1\ssp\frac{d_{m-1}(s'_0,\delta',\varepsilon')}{(q;q)_{m-1}}.
	\end{equation}
	This proves the first identity. Here $d_1$ at $s_0=u_N$
	has the nonzero constant term $1-\zeta s+\delta$, so
	$\delta'$ is an element of
	$\Bbbk_0(\delta,\varepsilon)[[y_N]]$.

	For $\mathcal R_N$, let $\psi$, $b$ and $\mathcal A$ be as
	in \eqref{eq:hbA}, and work in the fraction field of
	$\Bbbk_0(\delta,\varepsilon)[[y_1,\ldots,y_N]]$. At
	$s_0=u_N$, the prefactor of $\mathcal R_N$ is
	$(1-s_0)^{-1}\prod_{i<N}\psi(u_i)$ times that of
	$\mathcal R'_{N-1}$. We absorb this factor into the
	Pfaffian by scaling the indices $i<N$ by $\psi(u_i)$ and
	the index $N$ by $(1-s_0)^{-1}$. By \eqref{eq:ks1}, the
	scaled entries of the index $N$ are $d_1b'(u_i)$, and for
	odd $N$ the border has the entries $\psi(u_i)b(u_i)$,
	$i<N$, and $d_1$.

	For even $N$, moving the index $N$ to the first
	position gives the sign $-1$. The index $N$ now forms
	the border for the remaining $N-1$ variables, with
	entries $-d_1b'(u_i)$. We extract $-d_1$, and then add
	$\psi(u_i)b(u_i)$ times the border row and column to the
	index $i$. By \eqref{eq:ks2}, the result is $d_1$ times
	the Pfaffian with border $b'(u_i)$ and bulk
	$\mathcal A'(u_i,u_j)$.

	For odd $N$, we subtract $b'(u_i)$ times the row and
	column of the index $0$ from those of the index $i<N$.
	This gives the same bulk by \eqref{eq:ks2}, and the only
	nonzero entry of the index $N$ is the border entry $d_1$.
	Thus only the matchings with the pair $(0,N)$ contribute,
	and moving the index $N$ next to $0$ gives the sign
	$(-1)^{N-1}=1$. This proves the second identity.
\end{proof}

\subsection{Interpolation and the column shift}

\begin{proof}[Proof of \Cref{thm:four} and \Cref{cor:uniform}]
	We prove $\Delta_N=0$ by induction on $N$, for all
	$p\ge1$ simultaneously; the case $N=0$ is $1=1$.
	Let $N\ge1$. By the induction hypothesis,
	$\Delta_{N-1}=0$ as a polynomial in
	$s_0,\delta,\varepsilon$, so we may substitute the
	parameters \eqref{eq:shifted} at $s_0=u_N$, and
	\Cref{lem:reduction} gives
	$\Delta_N(u_N,\delta,\varepsilon)=0$. Both sides of
	\eqref{eq:four} are symmetric in $u$, hence
	$\Delta_N(u_i,\delta,\varepsilon)=0$ for all $i$. By
	\eqref{eq:Deltadeg}, the polynomial
	$\Delta_N(s_0,\delta,\varepsilon)-\Delta_N(s_0,0,0)$ has
	degree at most $N-1$ in $s_0$. It has the $N$ distinct
	roots $u_i$ in the domain
	$\Bbbk_0(\delta,\varepsilon)[[y_1,\ldots,y_N]]$, which
	contains $\mathbb A[\delta,\varepsilon]$. Therefore,
	\begin{equation}
		\label{eq:indep}
		\Delta_N(s_0,\delta,\varepsilon)=\Delta_N(s_0,0,0).
	\end{equation}
	This is an identity of polynomials in
	$s_0,\delta,\varepsilon$, so we may specialize
	$(\delta,\varepsilon)$ to polynomials in $s_0$.

	For a sequence $\mathbf s$ of column parameters, denote by
	$U_N(\mathbf s)$ and $V_N$ the left and the right
	sides of \eqref{eq:uniform}; $V_N$ does not depend on
	$\mathbf s$. At the point of
	\Cref{lem:boundaries}(a), the left side of
	\eqref{eq:four} is $U_N(\mathbf s)$, and scaling the
	indices $i\ge1$ of the Pfaffian by $1-s_0u_i$ shows that
	the right side is $V_N$. At the point of
	\Cref{lem:boundaries}(b), only the signatures with all
	parts positive contribute. By \eqref{eq:colshift} and by
	scaling the indices $i\ge1$ of the Pfaffian by $u_i-s_0$,
	the left and the right sides of \eqref{eq:four} are
	\begin{equation}
		\label{eq:bd-sides}
		\prod_{i=1}^N\frac{u_i-s_0}{1-s_0u_i}\ssp U_N(\tau\mathbf s)
		\qquad\text{and}\qquad
		\prod_{i=1}^N\frac{u_i-s_0}{1-s_0u_i}\ssp V_N.
	\end{equation}
	Thus \eqref{eq:indep} at these two points reads
	\begin{equation}
		\label{eq:shift-defect}
		\prod_{i=1}^N(1-s_0u_i)\ssp\bigl(U_N(\mathbf s)-V_N\bigr)
		=\prod_{i=1}^N(u_i-s_0)\ssp\bigl(U_N(\tau\mathbf s)-V_N\bigr).
	\end{equation}

	Let $p=1$, so that $\tau\mathbf s=(s,s,\ldots)$ does
	not involve $s_0$. Both sides of
	\eqref{eq:shift-defect} belong to $\mathbb A[s_0]$.
	Since $s\in\Bbbk_0$, the evaluation at $s_0=s$ fixes
	$s,y_1,\ldots,y_N$, and hence every $u_i$. The summands
	of $\prod_i(1-s_0u_i)\ssp U_N(\mathbf s)$ have bounded
	degree in $s_0$ and satisfy \eqref{eq:order} uniformly, so
	the evaluation may be performed termwise, with the
	result $\prod_i(1-su_i)\ssp U_N(s,s,\ldots)$. Since
	$u_i-s=y_i(1-su_i)$
	and $1-su_i$ is a unit of $\mathbb A$, we get
	\begin{equation}
		\label{eq:constant-seq}
		(1-y_1\cdots y_N)\bigl(U_N(s,s,\ldots)-V_N\bigr)=0,
	\end{equation}
	and hence $U_N(s,s,\ldots)=V_N$. Now
	\eqref{eq:shift-defect} gives $U_N(\mathbf s)=V_N$
	for $p=1$. For $p\ge2$, the sequence $\tau\mathbf s$
	is of the same form with $p-1$ in place of $p$, and
	induction on $p$ gives $U_N(\mathbf s)=V_N$ for all
	$p$. This is \Cref{cor:uniform}. It states that
	$\Delta_N$ vanishes at the point of
	\Cref{lem:boundaries}(a). By \eqref{eq:indep},
	$\Delta_N(s_0,0,0)=0$, and then $\Delta_N=0$. This
	completes the proof.
\end{proof}

\section{Specializations}
\label{sec:special}

In this section, we recover the identities of Gavrilova
and of Fischer and Gangl from \eqref{eq:four}.

\subsection{The case \texorpdfstring{$\delta=\varepsilon=0$}{delta=epsilon=0}}

\begin{corollary}\label{cor:main}
	Let $N\ge0$. In the formal regime,
	\begin{multline}
		\label{eq:main}
		\sum_{\lambda\in\Sign_N}\F_\lambda(u_1,\ldots,u_N)\ \frac{(\zeta s_0;q)_{m_0(\lambda)}}{(q;q)_{m_0(\lambda)}}\prod_{x\ge1}H_{m_x(\lambda)}(\zeta;s_x)
		\\
		=\prod_{i=1}^{N}\frac{1-\zeta u_i}{(1-u_i)(1-s_0u_i)}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{u_i-u_j}\ \pf_{\chi\le i<j\le N}[\mathcal K_{ij}],
	\end{multline}
	where
	\begin{equation}
		\label{eq:Kentries}
		\mathcal K_{0j}=1-s_0,\qquad
		\mathcal K_{ij}=\frac{(u_i-u_j)\ssp K_{s_0}(u_i,u_j)}{(1-u_iu_j)(1-qu_iu_j)}\quad(i\ge1),
	\end{equation}
	with
	\begin{equation}
		\label{eq:Ks0}
		K_{s_0}(u,v)=(1-q)(1-s_0u)(1-s_0v)+(1-s_0)(q-s_0)(1-uv).
	\end{equation}
\end{corollary}
\begin{proof}
	Set $\delta=\varepsilon=0$ in \eqref{eq:four} and
	scale the indices $i\ge1$ of the Pfaffian by
	$1-\zeta u_i$.
\end{proof}
For $s_0=0$, we have $K_0(u,v)=1-quv$, and by Schur's
identity, as in the proof of \Cref{thm:special-fg}(b)
below, the right side of \eqref{eq:main} is that of
\eqref{eq:warnaar}. At $s_x=0$, $x\ge0$, the identity
\eqref{eq:main} becomes \eqref{eq:warnaar}.

\subsection{A curve in the \texorpdfstring{$(\delta,\varepsilon)$}{(delta,epsilon)} plane}

The refinement parameter of Gavrilova's identity, for
$\zeta=1$, and that of the Pfaffian identity of Fischer
and Gangl, for $\zeta=-q^{1/2}$, run over the following
curve in the $(\delta,\varepsilon)$ plane; see
\Cref{thm:special-gav} and \Cref{thm:special-fg}(a),
respectively. For $\theta\ne0$, put
\begin{equation}
	\label{eq:slice}
	\delta=\frac{s_0}\theta
	- \zeta\theta,\qquad \varepsilon=\Bigl(\frac{s_0}\theta-\zeta\theta\Bigr)\Bigl(q\theta-\frac{\zeta s_0}\theta\Bigr).
\end{equation}
At $\theta=1$, this is the point of
\Cref{lem:boundaries}(a). For $s_0=\zeta\theta^2$, we
have $\delta=\varepsilon=0$, as in \Cref{cor:main}.

\begin{lemma}\label{lem:slice}
	For $\delta$ and $\varepsilon$ as in \eqref{eq:slice},
	one has $d_1=(1+s_0/\theta)(1-\zeta\theta)$ and, for
	$m\ge0$,
	\begin{equation}
		\label{eq:drecslice}
		d_{m+2}=(1-\zeta)(1+s_0q^{m+1})d_{m+1}+\zeta\Bigl(1
		- \frac{s_0^2}{\theta^2}q^m\Bigr)(1
		- \theta^2q^{m+1})d_m.
	\end{equation}
\end{lemma}
\begin{proof}
	We have
	\begin{equation}
		\label{eq:eps-theta}
		\varepsilon=qs_0+\zeta^2s_0-\zeta s_0^2\theta^{-2}-\zeta q\theta^2,
	\end{equation}
	and substituting this into \eqref{eq:drec} gives
	\eqref{eq:drecslice}.
\end{proof}
For $\zeta\ne0$, the recurrence \eqref{eq:drecslice} is, up
to normalization, that of the associated continuous
$q$-ultraspherical polynomials
\cite[(2.2)]{BustozIsmail1982}. Namely, for
$e^{-2\mathbf i\omega}=-\zeta$, the quantities
$e^{\mathbf im\omega}d_m/(\theta^2q;q)_m$ satisfy the
latter recurrence with $\alpha=\theta^2$,
$\beta=-s_0\theta^{-2}$ and $x=\cos\omega$ in the
notation there, whereas the value of $d_1$ is in general
different from the one corresponding to these
polynomials.

\subsection{Gavrilova's identity}
\label{sub:gavrilova}

For even $N$ and a parameter $\gamma\ne0$, the identity
\cite[Thm.~1.1]{gavrilova2021refined} (Theorem~1.2 in the
arXiv version) reads
\begin{multline}
	\label{eq:gav}
	\sum_{\lambda}\F_\lambda(u_1,\ldots,u_N)\
	\frac{(s_0^{2}\gamma^{-1};q^2)_{m_0(\lambda)/2}\ssp(\gamma q;q^2)_{m_0(\lambda)/2}}{(q;q)_{m_0(\lambda)}}
	\prod_{x\ge1}\frac{(s_x^{2};q^{2})_{m_x(\lambda)/2}}{(q^{2};q^{2})_{m_x(\lambda)/2}}
	\\
	= \prod_{i=1}^{N}\frac{1}{1-s_0u_i}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{u_i-u_j}\ \pf_{1\le i<j\le N}\Bigl[\frac{(u_i-u_j)\ssp K_{s_0,\gamma}(u_i,u_j)}{(1-u_iu_j)(1-qu_iu_j)}\Bigr],
\end{multline}
where the sum is over the signatures $\lambda\in\Sign_N$
with all multiplicities even, and
\begin{equation}
	\label{eq:K}
	K_{s_0,\gamma}(u,v)\coloneqq (1-q)(1-s_0u)(1-s_0v)+(1-\gamma)(q-s_0^2\gamma^{-1})(1-uv),
\end{equation}
so that $K_{s_0,s_0}=K_{s_0}$ in \eqref{eq:Ks0}. The
function $K_{s_0,\gamma}$ is also the numerator in the
determinant of \cite[Thm.~1.2]{petrov2020refined} with
spatial inhomogeneities equal to $1$. The
Hall--Littlewood parameter $t$ of
\cite{gavrilova2021refined} is our $q$, and her $s_0$ is
ours. The identity is proved there for $q\in(0,1)$ and
${\sup_{i,x}|(u_i-s_x)/(1-s_xu_i)|<1}$. At $s_x=0$,
\eqref{eq:gav} is the identity of
\cite[Thm.~7]{betea2015refined} with the refinement
parameter $\gamma q$, and that of
\cite[Thm.~5]{wheeler2015refined} with the refinement
parameter $\gamma$.

We obtain \eqref{eq:gav} from \eqref{eq:four} at
$\zeta=1$, with $(\delta,\varepsilon)$ on the curve
\eqref{eq:slice}. The weights of the columns $x\ge1$ are
then as follows.

\begin{lemma}\label{lem:Hone}
	We have
	\begin{equation}
		\label{eq:Hone}
		H_m(1;s)=
		\begin{cases}
			\dfrac{(s^2;q^2)_{m/2}}{(q^2;q^2)_{m/2}}, & m \text{ even},\\[8pt]
			0,                                        & m\text{ odd}.
		\end{cases}
	\end{equation}
\end{lemma}
\begin{proof}
	By \eqref{eq:E14} at $z$ and at $-z$,
	\begin{equation}
		\label{eq:Hone-func}
		(1-z^2)\ssp E_s(z)E_s(-z)=(1-s^2z^2)\ssp E_s(qz)E_s(-qz),
	\end{equation}
	and the resulting recurrence for the coefficients
	$H_m(1;s)$ of $E_s(z)E_s(-z)$ gives \eqref{eq:Hone}.
\end{proof}

\begin{theorem}\label{thm:special-gav}
	Let $\zeta=1$, and let $\delta$ and $\varepsilon$ be
	as in \eqref{eq:slice}. Then, with
	$\mathcal N_{s_0,\delta,\varepsilon}$, $\mathcal A_{0j}$
	and $K_{s_0,\gamma}$ from \eqref{eq:Nnum},
	\eqref{eq:Aentries} and \eqref{eq:K}, for $k\ge0$,
	\begin{equation}
		\label{eq:kernelGav}
		\begin{gathered}
			d_{2k}=(s_0^2\theta^{-2};q^2)_k\ssp(\theta^2q;q^2)_k,\\
			\mathcal N_{s_0,\delta,\varepsilon}(u,v)=(1-u)(1-v)\ssp K_{s_0,\theta^2}(u,v),\qquad
			\mathcal A_{0j}=(1-u_j)(1+s_0/\theta)(1-\theta).
		\end{gathered}
	\end{equation}
	For even $N$, \eqref{eq:four} is \eqref{eq:gav} in the
	formal regime, with arbitrary $\gamma=\theta^2$. For
	odd $N$, sum over all $\lambda\in\Sign_N$ with
	$m_0(\lambda)$ odd and $m_x(\lambda)$ even for $x\ge1$.
	With $k=(m_0(\lambda)-1)/2$ in each summand, we have in
	the formal regime
	\begin{multline}
		\label{eq:oddgav}
		\sum_\lambda\F_\lambda(u_1,\ldots,u_N)\ \frac{(s_0^2\theta^{-2}q;q^2)_k\ssp(\theta^2q^2;q^2)_k}{(q;q)_{2k+1}}\prod_{x\ge1}\frac{(s_x^{2};q^{2})_{m_x(\lambda)/2}}{(q^{2};q^{2})_{m_x(\lambda)/2}}
		\\
		=\prod_{i=1}^N\frac1{1-s_0u_i}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{u_i-u_j}\ \pf_{0\le i<j\le N}\Bigl[\frac{(u_i-u_j)\ssp K_{s_0,\theta^2}(u_i,u_j)}{(1-u_iu_j)(1-qu_iu_j)}\Bigr],
	\end{multline}
	where the entries with $i=0$ are equal to $1$.
\end{theorem}
\begin{proof}
	At $\zeta=1$, the recurrence \eqref{eq:drecslice} becomes
	two-step. It gives the stated product for $d_{2k}$, and
	\begin{equation}
		\label{eq:d-odd}
		d_{2k+1}=(1+s_0/\theta)(1-\theta)\ssp(s_0^2\theta^{-2}q;q^2)_k\ssp(\theta^2q^2;q^2)_k.
	\end{equation}
	The last two identities in \eqref{eq:kernelGav}
	follow by expansion.

	By \eqref{eq:Hone}, only even multiplicities occur in the
	columns $x\ge1$, hence $m_0(\lambda)\equiv N\pmod2$. For
	even $N$, the weights match those in \eqref{eq:gav}, and
	scaling the indices $i\ge1$ of the Pfaffian by $1-u_i$
	extracts $\prod_i(1-u_i)$, which cancels the
	corresponding prefactor. For odd $N$, we scale the
	indices $i\ge1$ in the same way and cancel
	$(1+s_0/\theta)(1-\theta)$ on both sides. Both sides are
	then coefficientwise Laurent polynomials in $\theta$, so
	\eqref{eq:oddgav} holds for every $\theta\ne0$.
\end{proof}

\begin{remark}\label{rem:gav}
	The assumptions of \cite{gavrilova2021refined} imply
	those of \Cref{cor:analytic}, which therefore contains
	\eqref{eq:gav} as a numerical identity. For $\zeta=1$
	and even $N$, only the $d_{2k}$ occur in
	\eqref{eq:four}, and by \eqref{eq:drec}
	and \eqref{eq:Nnum} neither side
	depends on $\delta$. Thus in this case the refinement by
	$\varepsilon$ is that of \eqref{eq:gav}, with
	$\varepsilon=(1+q)s_0-s_0^2\gamma^{-1}-q\gamma$. For
	$\zeta=1$ and odd $N$, both sides of \eqref{eq:four} are
	$d_1$ times expressions independent of $\delta$, and for
	the same $\varepsilon$ the identity is equivalent to
	\eqref{eq:oddgav} with $\theta^2=\gamma$.

	The identity \eqref{eq:oddgav} also follows from
	\eqref{eq:gav} in $N+1$ variables. Set $s_0=u_{N+1}$
	in \eqref{eq:gav}, remove a zero part on the left side
	by \Cref{lem:zeropart}, and reduce the Pfaffian as in
	the proof of \Cref{lem:reduction}. After cancelling
	common factors, this gives \eqref{eq:oddgav} with
	$(s_0,\theta^2)$ replaced by $(qu_{N+1},q\gamma)$. After
	multiplication by $\prod_{i=1}^N(1-s_0u_i)$, both sides
	of \eqref{eq:oddgav} are polynomials in $s_0$ of bounded
	degree, so the identity holds for all $s_0$. At $s_x=0$,
	this passage from $N+1$ to $N$ variables amounts to
	setting one variable to zero, as in
	\cite[\S4.7]{betea2016refined}.

	\Cref{cor:main} also follows from its case $\zeta=1$,
	which is \eqref{eq:gav} at $\gamma=s_0$ for even $N$ and
	\eqref{eq:oddgav} at $\theta^2=s_0$ for odd $N$. Indeed,
	multiplying \eqref{eq:main} by
	$\prod_i(1-q\zeta u_i)/(1-\zeta u_i)$ replaces $\zeta$ by
	$q\zeta$ on both sides. For the left side, apply the
	Pieri rule \cite[(4.18)]{BorodinPetrov2016inhom} at
	$v=\zeta$, and sum over $\lambda$ column by column; by
	\eqref{eq:E14} and \eqref{eq:H15}, the weights at $\zeta$
	turn into those at $q\zeta$. This gives the cases
	$\zeta=1,q,q^2,\ldots$, and both sides of
	\eqref{eq:main} are coefficientwise polynomials in
	$\zeta$.
\end{remark}

\subsection{The identities of Fischer and Gangl}
\label{sub:FG}

The Pfaffian identity of Fischer and Gangl was
conjectured in
\cite[Conj.~8.2]{FischerHongesberg2025Robbins} and proved
in \cite[Thm.~1.2]{FischerGangl2026SpinHallLittlewood}.
Put $a=q^{1/2}$. In the formal regime, for $N\ge0$ and a
parameter $\theta\ne0$ (their~$\gamma$), it reads
\begin{multline}
	\label{eq:fg}
	\sum_{\lambda\in\Sign_N}\F_\lambda(u_1,\ldots,u_N)\
	\frac{(-\theta a;a)_{m_0(\lambda)}\ssp(-\theta^{-1}s_0;a)_{m_0(\lambda)}}{(q;q)_{m_0(\lambda)}}
	\prod_{x\ge1}\frac{(-s_x;a)_{m_x(\lambda)}}{(a;a)_{m_x(\lambda)}}
	\\
	= \prod_{i=1}^{N}\frac{1+a}{1-u_i}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{u_i-u_j}\
	\pf_{\chi\le i<j\le N}[\mathcal B_{ij}],
\end{multline}
where
\begin{equation}
	\label{eq:fgC}
	\begin{aligned}
		\mathcal B_{0j} &\coloneqq1+(\theta-1)\frac{(a-\theta^{-1}s_0)(1-u_j)}{(1+a)(1-s_0u_j)},\\
		\mathcal B_{ij} &\coloneqq\frac{(u_i-u_j)\ssp M_\theta(u_i,u_j)}{(1+a)(1-u_iu_j)(1-qu_iu_j)}\qquad(i\ge1),
	\end{aligned}
\end{equation}
and
\begin{multline}
	\label{eq:fgamma}
	M_\theta(u,v)\coloneqq(1+q)(1-auv)+(u+v)(a-q)
	\\*
	+(\theta-1)\frac{(a-\theta^{-1}s_0)(1-uv)}{(1+a)(1-s_0u)(1-s_0v)}
	\Bigl((1+a)(1+\theta^{-1}s_0)(1+q\theta uv)
	\\*
	+(1+\theta)(q-\theta^{-1}s_0)(1-auv)-(1+\theta)a(a+\theta^{-1}s_0)(u+v)\Bigr).
\end{multline}
At $\theta=1$ and $s_x=-a^{-1}$ for all $x\ge0$, in the
variables \eqref{eq:intro-x} with $s=-a^{-1}$, both sides
of \eqref{eq:fg} are $a^{\binom N2}\prod_i(a-y_i)$ times
the sides of the identity
\cite[Thm.~1.1]{FischerHongesberg2025Robbins} for the
modified Robbins polynomials with $w=-(a+a^{-1})$; see
\cite[\S8]{FischerHongesberg2025Robbins},
\cite[Lemma~1.5]{FischerGangl2026SpinHallLittlewood}, and
\Cref{rem:bounded-robbins}. In the same way, $\theta=1$
and $s_x=-a$ for all $x\ge0$ give the identity of
\cite[Cor.~1.2]{FischerHongesberg2025Robbins} over weakly
decreasing sequences. For $s_0=0$, one may also set
$\theta=0$ in \eqref{eq:fg}, and at $s_x=0$ this is
Kawanaka's identity, as noted in
\cite{FischerHongesberg2025Robbins},
\cite{FischerGangl2026SpinHallLittlewood}.

The product identity
\cite[Thm.~1.1]{FischerGangl2026SpinHallLittlewood} reads
\begin{equation}
	\label{eq:fgprod}
	\sum_{\lambda\in\Sign_N}\F_\lambda(u_1,\ldots,u_N)\prod_{x\ge0}\frac{(-s_x;q)_{m_x(\lambda)}}{(q;q)_{m_x(\lambda)}}
	=\prod_{i=1}^{N}\frac{1}{1-u_i}\prod_{1\le i<j\le N}\frac{1-qu_iu_j}{1-u_iu_j}.
\end{equation}
At $s_x=-q^{-1}$ for all $x\ge0$, in the variables
\eqref{eq:intro-x} with $s=-q^{-1}$, the identity
\eqref{eq:fgprod} is, up to normalization,
\cite[(1.4)]{Fischer2024Bounded} with $w=-(q+1+q^{-1})$;
see \cite[\S8]{FischerHongesberg2025Robbins}.

\begin{lemma}\label{lem:Hends}
	We have
	\begin{equation}
		\label{eq:Hends}
		H_m(0;s)=\frac{(-s;q)_m}{(q;q)_m},\qquad
		H_m(-a;s)=\frac{(-s;a)_m}{(a;a)_m}.
	\end{equation}
\end{lemma}
\begin{proof}
	The first formula is \eqref{eq:Hexplicit}. The series
	$E_s(z)E_s(az)=\sum_mH_m(-a;s)z^m$ satisfies
	\begin{equation}
		\label{eq:W-func}
		(1-z)\ssp E_s(z)E_s(az)=(1+sz)\ssp E_s(az)E_s(a^2z)
	\end{equation}
	by \eqref{eq:E14}, since $q=a^2$. Comparing coefficients
	gives the second formula.
\end{proof}

\begin{theorem}\label{thm:special-fg}
	\begin{enumerate}[\rm(a)]
		\item Let $\zeta=-a$, $\theta\ne0$, and let $\delta$ and
		$\varepsilon$ be as in \eqref{eq:slice}. Then,
		with $\mathcal N_{s_0,\delta,\varepsilon}$ and
		$\mathcal A_{0j}$ from \eqref{eq:Nnum} and
		\eqref{eq:Aentries},
		\begin{equation}
			\label{eq:kernelFG}
			\begin{aligned}
				d_m                                        &=(-\theta a;a)_m\ssp(-\theta^{-1}s_0;a)_m,\\
				\mathcal N_{s_0,\delta,\varepsilon}(u,v) &=(1+a)(1-s_0u)(1-s_0v)\ssp M_\theta(u,v),\\
				\mathcal A_{0j}                            &=(1+a)(1-s_0u_j)\ssp\mathcal B_{0j},
			\end{aligned}
		\end{equation}
		with $\mathcal B_{0j}$ and $M_\theta$ from \eqref{eq:fgC}
		and \eqref{eq:fgamma}. Thus \eqref{eq:four} becomes
		\eqref{eq:fg}. In particular, it contains
		\cite[Thm.~1.1 and Cor.~1.2]{FischerHongesberg2025Robbins}.
		\item Let $\zeta=0$. Then $Q_0(u,v)=1-quv$, and
		\eqref{eq:uniform} is \eqref{eq:fgprod}.
	\end{enumerate}
\end{theorem}
\begin{proof}
	(a) Put $X=\theta a^{m+1}$, $Y=\theta^{-1}s_0a^m$. The
	proposed $d_m$ has the correct initial values and the
	successive ratios $(1+X)(1+Y)$ and $(1+aX)(1+aY)$.
	Hence \eqref{eq:drecslice} is $d_m(1+X)(1+Y)$ times the
	identity
	\begin{equation}
		\label{eq:FG-ratio}
		(1+aX)(1+aY)=(1+a)(1+aXY)-a(1-X)(1-Y).
	\end{equation}
	The last two identities in \eqref{eq:kernelFG} follow
	by clearing denominators and expanding.
	\Cref{lem:Hends} gives the weights of the columns
	$x\ge1$, while \eqref{eq:kernelFG} gives
	\begin{equation}
		\label{eq:A-FG}
		\mathcal A_{ij}=(1+a)^2(1-s_0u_i)(1-s_0u_j)\ssp\mathcal B_{ij},\qquad 1\le i<j\le N.
	\end{equation}
	Scaling the indices $i\ge1$ of the Pfaffian extracts
	$\prod_i(1+a)(1-s_0u_i)$ in both parities.

	The specialization $s_x=-a^{-1}$ requires care, since
	there $1-qu_iu_j$ vanishes at $y_1=\cdots=y_N=0$. Each
	matching contains each such factor at most once in a
	denominator, so we cancel these factors against the
	prefactor before specializing. On both
	sides, $s$ and $s_x$ then enter the denominators of the
	coefficients only through the factors $1-s^2$ and
	$1-ss_x$, which are nonzero at $s=s_x=-a^{-1}$.

	(b) By \Cref{lem:Hends}, the left side of
	\eqref{eq:uniform} at $\zeta=0$ is the left side of
	\eqref{eq:fgprod}. At $\zeta=0$, the entries
	\eqref{eq:Centries} are
	\begin{equation}
		\label{eq:S-array}
		\mathcal C_{0j}=1,\qquad
		\mathcal C_{ij}=\frac{u_i-u_j}{1-u_iu_j}\quad(i\ge1);
	\end{equation}
	the border is the case $u_0=1$ of the second formula.
	Schur's Pfaffian identity
	\cite[Ch.~III, \S8, Ex.~5]{Macdonald1995} in the
	variables $(1+u_i)/(1-u_i)$ gives
	\begin{equation}
		\label{eq:schur}
		\pf_{\chi\le i<j\le N}[\mathcal C_{ij}]=\prod_{1\le i<j\le N}\frac{u_i-u_j}{1-u_iu_j}
	\end{equation}
	in both parities.
\end{proof}
Thus the parameter $\gamma$ of
\cite{FischerGangl2026SpinHallLittlewood} is the
parameter $\theta$ of the curve \eqref{eq:slice}, whereas
the parameter $\gamma$ of \cite{gavrilova2021refined} is
$\theta^2$.

\section{A bounded Littlewood identity}
\label{sec:bounded}

In this section, we sum over signatures with bounded
parts and give a second proof of \Cref{thm:four}.

\subsection{The shuffle product}

For $T\subseteq[N]=\{1,\ldots,N\}$ and any tuple
$z=(z_1,\ldots,z_N)$, write $z_T=(z_i)_{i\in T}$ and
$z_T^{-1}=(z_i^{-1})_{i\in T}$. For a sequence
$f=(f_N)_{N\ge0}$ of symmetric rational functions in $N$
variables, we suppress the subscript and write
$f(u_T)=f_{|T|}(u_T)$. The shuffle product of
two such sequences $f$ and $g$ is
\begin{equation}
	\label{eq:shuffle}
	(f*g)(u)=\sum_{S\sqcup T=[N]}f(u_S)g(u_T)
	\prod_{i\in T,\ j\in S}\frac{u_i-qu_j}{u_i-u_j}.
\end{equation}
For a nonzero rational function $h$ of one variable,
let
\begin{equation}
	\label{eq:shuffle-actions}
	(hf)(u)=\Bigl(\prod_i h(u_i)\Bigr)f(u),\qquad
	f^\#(u)=\Bigl(\prod_i u_i^{-1}\Bigr)f(u_1^{-1},\ldots,u_N^{-1}).
\end{equation}

\begin{lemma}\label{lem:shuffle}
	The sequences with $f_0=1$ form a group under $*$,
	with unit $e=(1,0,0,\ldots)$. We have
	\begin{equation}
		\label{eq:shuffle-rules}
		h(f*g)=(hf)*(hg),\qquad
		(f*g)^\#=g^\#*f^\#,\qquad (f^\#)^\#=f.
	\end{equation}
\end{lemma}
\begin{proof}
	Permuting the variables permutes the ordered
	decompositions in \eqref{eq:shuffle}, so the product is
	again a sequence of symmetric functions. Both ways of
	multiplying three sequences give the same sum over
	ordered decompositions into three sets, with one factor
	$(u_i-qu_j)/(u_i-u_j)$ whenever $i$ belongs to a later
	set than $j$. This proves associativity.
	Only the empty set contributes for the factor $e$, so $e$
	is the unit.
	For $N>0$, the term $S=\varnothing$ in $f*g=e$
	is $g_N(u)$, and all other terms involve $g_r$ with
	$r<N$. This determines a right inverse recursively.
	The same argument gives a left inverse, and the two
	coincide by associativity.

	The factors $h(u_i)$ split over $S$ and $T$.
	Inverting all variables interchanges $i$ and $j$ in each
	factor $(u_i-qu_j)/(u_i-u_j)$, which reverses the order
	of the two sequences. The factors $u_i^{-1}$ cancel upon
	applying $\#$ twice.
\end{proof}

\subsection{The bounded identity}

Let $L(u;c,\alpha,\beta)$ denote the right side of
\eqref{eq:four} with $(s_0,\delta,\varepsilon)$
replaced by $(c,\alpha,\beta)$. Write $V(u)=V_N$ for the
right side of \eqref{eq:uniform} in $N$ variables, as in
\Cref{sec:proof}. For $N=0$, both functions are $1$.
Put
\begin{equation}
	\label{eq:bounded-phi}
	\phi_c(v)=\frac{v-c}{1-cv},\qquad
	\Phi_x(v)=\prod_{r=0}^{x-1}\phi_{s_r}(v),\qquad \Phi_0(v)=1.
\end{equation}
In the sums below, $m_x=m_x(\lambda)$, and the condition
$\lambda_1\le k$ is vacuous for the empty signature.

\begin{theorem}\label{thm:bounded}
	Let $N\ge0$ and $k\ge1$. For independent pairs
	$(\delta,\varepsilon)$ and
	$(\tilde\delta,\tilde\varepsilon)$ of parameters, we have
	the rational function identity
	\begin{multline}
		\label{eq:bounded}
		\sum_{\substack{\lambda\in\Sign_N\\\lambda_1\le k}}
		\F_\lambda(u)\ \frac{d_{m_0}(s_0,\delta,\varepsilon)}{(q;q)_{m_0}}
		\Bigl(\prod_{x=1}^{k-1}H_{m_x}(\zeta;s_x)\Bigr)
		\frac{d_{m_k}(s_k,\tilde\delta,\tilde\varepsilon)}{(q;q)_{m_k}}
		\\
		=\sum_{S\sqcup T=[N]}\Bigl(\prod_{i\in T}\frac{\Phi_{k+1}(u_i)}{u_i}\Bigr)
		\prod_{i\in T,\ j\in S}\frac{u_i-qu_j}{u_i-u_j}
		\ L(u_S;s_0,\delta,\varepsilon)
		L(u_T^{-1};s_k,\tilde\delta,\tilde\varepsilon).
	\end{multline}
\end{theorem}
\begin{proof}
	For weights $w_x(m)$ with $w_x(0)=1$, put
	$B_x(u)=(q;q)_N w_x(N)\prod_i(1-s_xu_i)^{-1}$.
	Then
	\begin{equation}
		\label{eq:column-product}
		\sum_{\substack{\lambda\in\Sign_N\\\lambda_1\le k}}
		\F_\lambda(u)\prod_{x=0}^k w_x(m_x)
		=\bigl((\Phi_0B_0)*(\Phi_1B_1)*\cdots*(\Phi_kB_k)\bigr)(u).
	\end{equation}
	Indeed, group the permutations in \eqref{eq:F} by
	the sets of variables assigned to each part size.
	The orderings within a set of size $m$ contribute
	$(q;q)_m/(1-q)^m$ by \eqref{eq:q-symmetrizer},
	cancelling the $m$ factors $1-q$. Since the parts
	are weakly decreasing, the variable $u_i$ assigned
	to the larger of two distinct parts comes first in
	$(u_i-qu_j)/(u_i-u_j)$. Thus the larger part
	corresponds to the factor on the right in
	\eqref{eq:shuffle}.

	For indeterminates $c,\alpha,\beta$, put
	\begin{equation}
		\label{eq:bounded-columns}
		A_c(u)=(q;q)_N H_N(\zeta;c)\prod_i\frac1{1-cu_i},
		\qquad D_c(u)=d_N(c,\alpha,\beta)\prod_i\frac1{1-cu_i}.
	\end{equation}
	Write $L_c=L(\,\cdot\,;c,\alpha,\beta)$. We claim that
	\begin{equation}
		\label{eq:column-split}
		V=A_c*(\phi_c V),\qquad L_c=D_c*(\phi_c V).
	\end{equation}
	Take $p=1$ and the sequence $(c,s,s,\ldots)$ in
	\Cref{cor:uniform,thm:four}. Group the terms by
	the set of variables assigned to zero parts as in
	\eqref{eq:column-product}. Subtracting $1$ from the
	positive parts leaves, by \eqref{eq:colshift}, the
	factors $\phi_c$ and the left side of \eqref{eq:uniform}
	for the constant sequence $(s,s,\ldots)$. This sum is $V$
	by \eqref{eq:constant-seq} when at least one variable
	remains, and is $1$ for the empty set.
	To justify the grouping,
	first multiply by $\prod_{i<j}(u_i-u_j)$ to clear
	the denominators between the sets. By
	\eqref{eq:order}, each coefficient then involves
	only finitely many signatures. Both sides of
	\eqref{eq:column-split} are rational functions, and the
	change of variables in \eqref{eq:intro-x} is
	invertible, proving the claim.

	Since $\phi_c(1/v)=1/\phi_c(v)$ and
	$\phi_c A_c^\#=A_c$, applying $\#$ to the
	first identity in \eqref{eq:column-split} gives
	$\phi_c V^\#=V^\#*A_c$. Hence
	\begin{equation}
		\label{eq:V-inverse}
		V^\#*V=V^\#*A_c*(\phi_c V)=\phi_c(V^\#*V).
	\end{equation}
	For $N>0$, the product $\prod_i\phi_c(u_i)$ is not
	identically $1$ for indeterminate $c$. Thus $V^\#*V=e$,
	that is, $V^\#=V^{-1}$ in the group of
	\Cref{lem:shuffle}.
	Likewise $\phi_c D_c^\#=D_c$, so the second
	identity in \eqref{eq:column-split} gives
	$\phi_c L_c^\#=V^\#*D_c$. We obtain
	\begin{equation}
		\label{eq:column-ends}
		D_c=L_c*(\phi_c V)^{-1}=V*(\phi_c L_c^\#).
	\end{equation}

	Write $L=L(\,\cdot\,;s_0,\delta,\varepsilon)$ and
	$\tilde L=L(\,\cdot\,;s_k,\tilde\delta,\tilde\varepsilon)$.
	Take the weights in \eqref{eq:column-product} as in
	\eqref{eq:bounded}. Then $B_x=A_{s_x}$ for $0<x<k$, while
	$B_0=D_{s_0}$ with $(\alpha,\beta)=(\delta,\varepsilon)$
	and $B_k=D_{s_k}$ with
	$(\alpha,\beta)=(\tilde\delta,\tilde\varepsilon)$. By
	\eqref{eq:column-split} and \eqref{eq:column-ends}, the
	factors $\Phi_xB_x$ are
	\begin{equation}
		\label{eq:bounded-telescope}
		\Phi_xB_x=
		\begin{cases}
			L*(\Phi_1V)^{-1},&x=0,\\
			(\Phi_xV)*(\Phi_{x+1}V)^{-1},&0<x<k,\\
			(\Phi_kV)*(\Phi_{k+1}\tilde L^\#),&x=k.
		\end{cases}
	\end{equation}
	Cancelling adjacent inverse factors leaves
	$L*(\Phi_{k+1}\tilde L^\#)$, whose expansion is
	\eqref{eq:bounded}.
\end{proof}

\subsection{Specializations of the bounded identity}

\begin{corollary}\label{cor:bounded-uniform}
	For $N,k\ge0$, we have
	\begin{equation}
		\label{eq:bounded-uniform}
		\sum_{\substack{\lambda\in\Sign_N\\\lambda_1\le k}}
		\F_\lambda(u)\prod_{x=0}^k H_{m_x}(\zeta;s_x)
		=\sum_{S\sqcup T=[N]}\Bigl(\prod_{i\in T}\frac{\Phi_{k+1}(u_i)}{u_i}\Bigr)
		\prod_{i\in T,\ j\in S}\frac{u_i-qu_j}{u_i-u_j}
		\ V(u_S)V(u_T^{-1}).
	\end{equation}
	In particular, the sum is symmetric in $s_0,\ldots,s_k$.
\end{corollary}
\begin{proof}
	For $k\ge1$, both sides of \eqref{eq:bounded} are
	polynomial in
	$\delta,\varepsilon,\tilde\delta,\tilde\varepsilon$,
	so we may take the parameters of
	\Cref{lem:boundaries}(a) at both ends, with $s_k$ in place
	of $s_0$ at the column $k$. By \eqref{eq:bd-uniform},
	both functions $L$ then become $V$. For $k=0$, the left
	side is $A_{s_0}=V*(\phi_{s_0}V^\#)$ by
	\eqref{eq:column-split} and \eqref{eq:V-inverse}. The
	column parameters enter the right side of
	\eqref{eq:bounded-uniform} only through $\Phi_{k+1}$,
	which is symmetric in $s_0,\ldots,s_k$.
\end{proof}

\begin{remark}\label{rem:bounded-HL}
	Let $k\ge1$, $s_x=0$ for all $x$ and
	$\delta=\varepsilon=\tilde\delta=\tilde\varepsilon=0$.
	Then all $d_m=1$, and by \eqref{eq:F-HL}, the identity of
	\Cref{thm:bounded} becomes
	\begin{equation}
		\label{eq:bounded-HL}
		\sum_{\lambda_1\le k}P_\lambda(u;q)\prod_{x=1}^{k-1}h_{m_x(\lambda)}(-\zeta)
		=\sum_{S\sqcup T=[N]}\Bigl(\prod_{i\in T}u_i^k\Bigr)\ssp L(u_S,u_T^{-1};0,0,0),
	\end{equation}
	where $L(u;0,0,0)$ is the right side of
	\eqref{eq:warnaar}. This is
	\cite[Prop.~1.1]{Warnaar2006RogersSzego}. In
	\cite[Thm.~4.8]{RainsWarnaar2021bounded}, the right side
	is written as $(u_1\cdots u_N)^{k/2}$ times a
	Hall--Littlewood polynomial of type $\mathrm B_N$. The
	cases $\zeta=0$, $q$ and $-q^{1/2}$ of
	\eqref{eq:bounded-HL} are due, respectively, to Macdonald
	\cite[Ch.~III, \S5, Ex.~5]{Macdonald1995}, to Jouhet and
	Zeng \cite[Thm.~1, (8)]{JouhetZeng2005}, and to Ishikawa,
	Jouhet and Zeng \cite[Thm.~1]{IshikawaJouhetZeng2006}.
	For $s_x=0$, $\zeta=1$,
	$\delta=\varepsilon=\tilde\varepsilon=0$ and
	$\tilde\delta=-1$, the sum in \eqref{eq:bounded} is over
	partitions whose positive parts have even multiplicities,
	the terms with odd $|T|$ vanish by \eqref{eq:Aentries},
	and \eqref{eq:bounded} is
	\cite[Thm.~1, (7)]{JouhetZeng2005}.
\end{remark}

\begin{remark}\label{rem:bounded-robbins}
	Let $N\ge1$, $q=a^2$, $\zeta=-a$, $s_x=-a^{-1}$ for all
	$x$, and $w=-(a+a^{-1})$. By \Cref{lem:Hends},
	$H_1=-a^{-1}$ and $H_m=0$ for $m\ge2$, so signatures with
	repeated parts have weight zero. In the variables
	$y_i=\phi_{-a^{-1}}(u_i)$ of \eqref{eq:intro-x}, with
	$y=(y_1,\ldots,y_N)$, we have
	\begin{equation}
		\label{eq:bounded-robbins}
		\frac{a^{-\binom N2}}{\prod_i(a-y_i)}\ssp
		\F_\lambda(u)\prod_{x=0}^k H_{m_x}(-a;-a^{-1})
		=R^*_{(\lambda_N,\ldots,\lambda_1)}(y;1,1,w)
	\end{equation}
	for strictly decreasing $\lambda$ with $\lambda_1\le k$.
	Indeed, in \eqref{eq:F}, the one-variable factor
	including $H_1$ is $(a-y_i)y_i^{\lambda_i}$, and
	\begin{equation}
		\label{eq:robbins-cross}
		\frac{u_i-qu_j}{u_i-u_j}
		=a\frac{1+y_iy_j+wy_j}{y_i-y_j}.
	\end{equation}
	Reversing the order of the variables gives the
	symmetrization formula which defines the modified Robbins
	polynomials $R^*$
	\cite[Def.~2.1]{FischerHongesberg2025Robbins}; compare
	\cite[\S8]{FischerHongesberg2025Robbins}.

	Thus the left side of \eqref{eq:bounded-uniform},
	normalized as in \eqref{eq:bounded-robbins}, sums $R^*$
	over strictly increasing bottom rows with entries between
	$0$ and $k$. Denote the sum without the upper bound by
	$\mathcal U(y)$, with $\mathcal U(\varnothing)=1$. By
	\Cref{cor:uniform} and the cancellation in the proof of
	\Cref{thm:special-fg}(a), $\mathcal U$ is the rational
	function obtained from $V$ by the same normalization.
	At $w=-1$, this gives the unbounded sum of
	\cite[Thm.~1]{FischerHongesberg2026Bounded}.
	Since inversion of $u_i$ inverts $y_i$ and
	$(a-y_i^{-1})/(u_i(a-y_i))=y_i^{-1}$, the
	normalized right side becomes
	\begin{equation}
		\label{eq:robbins-subsets}
		\sum_{S\sqcup T=[N]}\Bigl(\prod_{j\in T}y_j^k\Bigr)
		\prod_{i\in S,\ j\in T}\frac{1+y_iy_j+wy_i}{y_j-y_i}
		\ \mathcal U(y_S)\mathcal U(y_T^{-1}).
	\end{equation}
	Here the powers of $a$ cancel since
	$\binom N2=\binom{|S|}2+\binom{|T|}2+|S||T|$. As $a$ is
	an indeterminate, we obtain a rational function identity
	in $w=-(a+a^{-1})$. It is
	\cite[Thm.~4]{FischerHongesberg2026Bounded} with the
	bound~$k$ and the kernel $1+xy+wx$. That theorem holds
	for a class of rational kernels, and is proved by a
	direct symmetrization. At $w=-1$ and $k\ge N-1$, the
	bounded sum is that of
	\cite[(2)]{FischerHongesberg2026Bounded}, and
	\eqref{eq:robbins-subsets} is the first identity of
	\cite[Thm.~5]{FischerHongesberg2026Bounded}. We do not
	obtain \cite[Thm.~2]{FischerHongesberg2026Bounded}, where
	the sum over subsets is replaced by $\mathcal U(y)$ times
	an explicit factor and a single Pfaffian.

	For $N\le k+1$, the bounded sum of this remark is also
	the overlap \cite[(4.2)]{JiangPozsgay2020} of two vectors
	of the XXZ spin chain with $k+1$ sites and anisotropy
	$-w/2$: an off-shell Bethe vector with the momenta
	$-\mathbf i\log y_i$ and the product state in which all
	spin configurations have equal weights. It is evaluated
	there as a sum over permutations.
\end{remark}

\begin{remark}\label{rem:bounded-det}
	Let $\zeta=0$ and $s_x=-q^{-1}$ for all $x$. By
	\Cref{lem:Hends}, $H_1=-q^{-1}$ and $H_m=0$ for $m\ge2$.
	In the variables $y_i=\phi_{-q^{-1}}(u_i)$, we have
	\begin{equation}
		\label{eq:fischer-cross}
		\frac{u_i-qu_j}{u_i-u_j}
		=\frac{q}{1+q}\cdot\frac{1+y_i+y_iy_j+wy_j}{y_i-y_j},
		\qquad w=-(q+1+q^{-1}),
	\end{equation}
	so the left side of \eqref{eq:bounded-uniform} is
	$\bigl(\frac q{1+q}\bigr)^{\binom N2}\prod_i\frac{q-y_i}{1+q}$
	times the left side of \cite[(1.8)]{Fischer2024Bounded}
	with the bound $k$. It is evaluated there as a single
	determinant divided by an explicit product. We do not
	obtain this evaluation. Up to the factor above,
	\eqref{eq:bounded-uniform} is
	\cite[Thm.~4]{FischerHongesberg2026Bounded} with the
	kernel $1+y+xy+wx$.

	For $k=1$ and $\zeta=s_0=0$, the right side of
	\eqref{eq:bounded-uniform} times
	$\prod_i(s_1^{-1}-u_i)(1-u_i)$ is the sum over subsets
	evaluated in
	\cite[Lemma~4.2]{GarbaliGaziDeGierMeadWheeler2026},
	with $s_1^{-1}$ denoted there by $a$.
\end{remark}

\begin{remark}\label{rem:bounded-tail}
	By \eqref{eq:Hexplicit}, $H_m(\zeta;-1)=0$ for
	$m\ge1$. Thus setting $s_x=-1$ for $x>k$ in the
	summands of \eqref{eq:uniform} truncates the sum to that
	in \eqref{eq:bounded-uniform}. The same truncation in
	\eqref{eq:four} leaves the weights of the column
	$0$ unchanged. Since $\phi_{-1}(v)=1$, the tail does not
	contract, and neither identity need hold. In the
	example of \Cref{sub:analytic-intro}, $k=0$ and only the
	zero part contributes, giving $1$ in place of
	$1/(1-u_1)$.
\end{remark}

\begin{remark}\label{rem:bounded-even}
	Let $k\ge1$, $s_x=0$ for all $x$, $\zeta=1$,
	$\delta=\tilde\delta=-1$, and let $N$ be even. By
	\eqref{eq:drec}, $d_m=0$ for odd $m$ and
	$d_{2j}=(-\varepsilon;q^2)_j$ in the column $0$, and
	similarly in the column $k$. Hence, by \eqref{eq:Hone},
	the sum in \eqref{eq:bounded} is over partitions with
	$\lambda_1\le k$ and all multiplicities even. Since
	$\mathcal A_{0j}=0$ in \eqref{eq:Aentries}, only the
	subsets $T$ of even size contribute to the right side.
	Each term contains two Pfaffians of
	\cite[Thm.~7]{betea2015refined}, with the refinement
	parameters $-\varepsilon$ and $-\tilde\varepsilon$. The
	resulting identity is a bounded analogue of
	\cite[(6.3.2)]{RainsWarnaar2021bounded} in the
	Hall--Littlewood case, with a sum over subsets on the
	right side. Bounded analogues of that identity and of a
	similar one for Schur functions are asked for in
	\cite[\S6.3]{RainsWarnaar2021bounded}. We do not consider
	Macdonald polynomials. At $q=0$, that is, for Schur
	functions, the same sum is a single Pfaffian divided by
	the Vandermonde determinant, by a case of
	\cite[Lemma~3.2]{SerebryakovSimm2025}. That lemma allows
	general weights, and it also gives a bounded analogue of
	\cite[(6.3.2)]{RainsWarnaar2021bounded} in the Schur
	case.
\end{remark}

\subsection{A second proof of the main result}
\label{sub:second-proof}

The proof of \Cref{thm:bounded} uses \Cref{thm:four} and
\Cref{cor:uniform} only through \eqref{eq:column-split}.
In this subsection, we prove \eqref{eq:column-split}
directly, as an identity of rational functions, and then
deduce \Cref{thm:four} and \Cref{cor:uniform} from it.
Here $A_c$ and $D_c$ are given by
\eqref{eq:bounded-columns}. The functions $V$ and $L_c$
are the explicit right sides of \eqref{eq:uniform} and
\eqref{eq:four}, and no sum over signatures enters the
first step. The cases of \eqref{eq:column-split} proved
in
\cite[Lemmas~4.1 and~5.1]{FischerGangl2026SpinHallLittlewood}
are described in \Cref{sub:method}.

Multiply the second identity in \eqref{eq:column-split}
by $\prod_i(1-cu_i)$. Its right side becomes
\begin{equation}
	\label{eq:second-Lambda}
	\Lambda_N(c,\alpha,\beta)\coloneqq
	\sum_{S\sqcup T=[N]}d_{|S|}(c,\alpha,\beta)
	\prod_{i\in T}(u_i-c)\ V(u_T)
	\prod_{i\in T,\ j\in S}\frac{u_i-qu_j}{u_i-u_j},
\end{equation}
and its left side becomes $\mathcal R_N$ of
\Cref{sec:proof} with
$(s_0,\delta,\varepsilon)=(c,\alpha,\beta)$. We prove
$\Lambda_N=\mathcal R_N$ by induction on $N$; the case
$N=0$ is $1=1$. Both sides are symmetric in $u$ and
polynomial in $c,\alpha,\beta$. By the proof of
\Cref{lem:degrees}, $d_m=d_m(c,\alpha,\beta)$ has degree
at most $m$ in $c$, and $d_m(c,\alpha,\beta)-d_m(c,0,0)$
has degree at most $m-1$. Hence $\Lambda_N$ has degree at
most $N$ in $c$, and
$\Lambda_N(c,\alpha,\beta)-\Lambda_N(c,0,0)$ has
degree at most $N-1$. The same holds for $\mathcal R_N$,
again by the proof of \Cref{lem:degrees}.

Let $N\ge1$ and $c=u_N$. The terms of
\eqref{eq:second-Lambda} with $N\in T$ vanish. For
$N\in S$, \eqref{eq:dshift} gives
$d_{|S|}(c,\alpha,\beta)=d_1\ssp d_{|S|-1}(c',\alpha',\beta')$,
where the primed parameters are given by
\eqref{eq:shifted} with
$(s_0,\delta,\varepsilon)=(c,\alpha,\beta)$.
For $i\in T$, we have
\begin{equation}
	\label{eq:second-node}
	(u_i-c)\ssp\frac{u_i-qu_N}{u_i-u_N}\Big|_{c=u_N}=u_i-c'.
\end{equation}
Thus $\Lambda_N|_{c=u_N}=d_1\Lambda'_{N-1}$, where the
prime denotes the variables $u_1,\ldots,u_{N-1}$ and the
parameters \eqref{eq:shifted} at $c=u_N$. The computation
in the proof of \Cref{lem:reduction} gives
$\mathcal R_N|_{c=u_N}=d_1\mathcal R'_{N-1}$ as an
identity of rational functions. By the induction
hypothesis and by symmetry, $\Lambda_N-\mathcal R_N$
vanishes at $c=u_1,\ldots,u_N$. As in the proof of
\Cref{thm:four}, the degree bounds then give
\begin{equation}
	\label{eq:second-indep}
	\Lambda_N(c,\alpha,\beta)-\mathcal R_N(c,\alpha,\beta)
	=\Lambda_N(c,0,0)-\mathcal R_N(c,0,0).
\end{equation}
At the point of \Cref{lem:boundaries}(b), one has
$d_m=0$ for $m\ge1$, so only $S=\varnothing$ contributes
to \eqref{eq:second-Lambda}, and
$\Lambda_N=\prod_i(u_i-c)\ssp V(u)$. By
\eqref{eq:bd-zerofree}, scaling the indices $i\ge1$ of
the Pfaffian by $u_i-c$ gives the same value for
$\mathcal R_N$. Since \eqref{eq:second-indep} is an
identity of polynomials in $\alpha,\beta$, we may
substitute this point, at which its left side vanishes.
Hence $\Lambda_N(c,0,0)=\mathcal R_N(c,0,0)$, and then
$\Lambda_N=\mathcal R_N$ by \eqref{eq:second-indep}. This
is the second identity in \eqref{eq:column-split}. The
first one is its case at the point of
\Cref{lem:boundaries}(a), where $D_c=A_c$ and $L_c=V$.

Let $\mathcal S_k(u)$ be the left side of \eqref{eq:four}
restricted to the signatures with $\lambda_1\le k$, and
write $L=L(\,\cdot\,;s_0,\delta,\varepsilon)$. By
\eqref{eq:column-product},
$\mathcal S_k=D_{s_0}*(\Phi_1A_{s_1})*\cdots*(\Phi_kA_{s_k})$,
where $(\alpha,\beta)=(\delta,\varepsilon)$ in $D_{s_0}$.
Applying \eqref{eq:column-split} to the columns
$0,1,\ldots,k$ in turn, with the first rule in
\eqref{eq:shuffle-rules}, we get
\begin{equation}
	\label{eq:second-chain}
	L=D_{s_0}*(\Phi_1V)=D_{s_0}*(\Phi_1A_{s_1})*(\Phi_2V)=\cdots
	=\mathcal S_k*(\Phi_{k+1}V).
\end{equation}
Expanding the last product gives
\begin{equation}
	\label{eq:second-remainder}
	L(u)-\mathcal S_k(u)=\sum_{\substack{S\sqcup T=[N]\\T\ne\varnothing}}
	\mathcal S_k(u_S)\prod_{i\in T}\Phi_{k+1}(u_i)\ V(u_T)
	\prod_{i\in T,\ j\in S}\frac{u_i-qu_j}{u_i-u_j},
\end{equation}
an identity of rational functions for every $k\ge0$ and
arbitrary column parameters.

In the formal regime, $s_x=s$ for $x\ge p$, so
$\Phi_{k+1}(u_i)=\Phi_p(u_i)\ssp y_i^{k+1-p}$ for
$k\ge p-1$. Multiply \eqref{eq:second-remainder} by
$\prod_{i<j}(u_i-u_j)$, which clears the denominators
$u_i-u_j$. Each summand on the right side becomes a power
series in $y_1,\ldots,y_N$ of order at least $k+1-p$;
here $V$ is a power series by the argument in the proof
of \Cref{lem:degrees}. By \eqref{eq:x-diff}, the product
$\prod_{i<j}(u_i-u_j)$ has order $\binom N2$, so
$L-\mathcal S_k$ has order at least $k+1-p-\binom N2$. By
\eqref{eq:order}, the same bound holds for the terms of
the left side of \eqref{eq:four} with $\lambda_1>k$.
Letting $k\to\infty$, we obtain
\eqref{eq:four} in the formal regime. This proves
\Cref{thm:four}, and \Cref{cor:uniform} is its case at
the point of \Cref{lem:boundaries}(a).

The proof in \Cref{sec:proof} interpolates the difference
of the two sides of \eqref{eq:four}, which involves the
infinite sum, and uses both special points. The proof in
this subsection interpolates a finite identity, and the
interpolation uses only the point of
\Cref{lem:boundaries}(b). This proof gives the remainder
of the partial sums explicitly.

\section{Analytic identities}
\label{sec:analytic}

In this section, we prove \eqref{eq:four} as an identity of
convergent series.

\subsection{An eventually constant tail}

Recall from \eqref{eq:bounded-phi} that
$\phi_c(v)=(v-c)/(1-cv)$. The case $N=0$ of
\eqref{eq:four} is $1=1$, and below we take $N\ge1$.

\begin{proposition}[Eventually constant columns]
	\label{prop:analytic}
	Fix $N,p\ge1$ and set $s_x=s$ for $x\ge p$. Let
	$\mathcal D_{N,p}$ be the set of complex parameters
	satisfying
	\begin{equation}
		\label{eq:an-domain}
		(q;q)_N\ne0,\qquad
		|u_i-s|<|1-su_i|,\qquad
		1-s_xu_i\ne0\quad(1\le i\le N,\ 0\le x<p),
	\end{equation}
	with $\zeta,\delta,\varepsilon$ unrestricted. Then
	$\mathcal D_{N,p}$ is connected. The sum in
	\eqref{eq:four} converges absolutely and locally
	uniformly on $\mathcal D_{N,p}$, and the identity
	holds there. All apparent poles of $\F_\lambda$ and of
	the right side in $\mathcal D_{N,p}$ are removable.
\end{proposition}
\begin{proof}
	The coefficients of $\F_\lambda$ in \eqref{eq:four} are
	locally uniformly bounded: the multiplicities sum to
	$N$, and only $p+1$ column parameters occur. Away from
	the diagonals, \eqref{eq:F} and $|\phi_s(u_i)|<1$ give,
	on a neighborhood of every point, constants
	$C<\infty$ and $0<\varrho<1$ such that
	\begin{equation}
		\label{eq:an-majorant}
		\Bigl|\F_\lambda(u)\ \frac{d_{m_0(\lambda)}}{(q;q)_{m_0(\lambda)}}\prod_{x\ge1}H_{m_x(\lambda)}(\zeta;s_x)\Bigr|\le C\varrho^{|\lambda|},
		\qquad \lambda\in\Sign_N.
	\end{equation}
	The columns $x<p$ change only $C$. To include a
	diagonal, choose disjoint small discs about the
	distinct coordinate values, and distinct radii within
	each group of equal coordinates. On the product of the
	resulting circles, the distances between the coordinates
	are bounded away from zero, so the bound holds there. The
	diagonal poles of $\F_\lambda$ are removable, and the
	maximum modulus principle extends the bound from this
	torus to the corresponding polydisc, uniformly on a
	smaller parameter neighborhood. Since at most $(n+1)^N$
	signatures $\lambda$ have $|\lambda|=n$,
	\eqref{eq:an-majorant} gives absolute local uniform
	convergence, and the sum is holomorphic.

	The inequalities in \eqref{eq:an-domain} imply
	$s^2\ne1$. In the coordinates of \eqref{eq:intro-x},
	$\mathcal D_{N,p}$ is the product of $\{q\colon
	(q;q)_N\ne0\}$, $\mathbb C\setminus\{-1,1\}$,
	$\mathbb C^p$, the unit $y$-polydisc, and
	$\mathbb C^3$, with the hypersurfaces
	\begin{equation}
		\label{eq:an-coordinate-poles}
		1+sy_i=0,\qquad
		1-ss_x+(s-s_x)y_i=0
		\quad(1\le i\le N,\ 0\le x<p)
	\end{equation}
	removed. As the complement of a proper analytic subset of
	a connected complex manifold, $\mathcal D_{N,p}$ is
	connected.

	Let us turn to the right side of \eqref{eq:four}. Expand
	the Pfaffian in matchings and cancel the factors
	$1-qu_iu_j$ against the prefactor. After clearing the
	remaining symmetric denominators, the numerator is
	alternating, and thus divisible by
	$\prod_{i<j}(u_i-u_j)$. The only remaining possible poles
	are at $u_i=1$, $s_0u_i=1$ and $u_iu_j=1$. The second is
	excluded by \eqref{eq:an-domain}. Since $\phi_s(1)=1$ and
	$\phi_s(u)\ssp\phi_s(1/u)=1$, the other two do not meet
	$\mathcal D_{N,p}$ either, and the right side is holomorphic
	there.

	By \eqref{eq:F}, \eqref{eq:Hexplicit}, \eqref{eq:drec}
	and the preceding cancellations, the Taylor coefficients
	of either side at the origin $y_1=\cdots=y_N=0$ are
	rational functions of the parameters, with denominators
	dividing a power of
	\begin{equation}
		\label{eq:an-coeff-denominator}
		(q;q)_N(1-s^2)\prod_{x=0}^{p-1}(1-ss_x).
	\end{equation}
	Where this product does not vanish, the origin belongs to
	$\mathcal D_{N,p}$. By local uniform convergence, the
	Taylor coefficients of the sum at the origin are the sums
	of the Taylor coefficients of its terms; by
	\eqref{eq:order} these sums are finite, and they are the
	coefficients in the formal regime of \Cref{def:formal}.
	Hence, \Cref{thm:four} gives equality on a nonempty open
	subset of $\mathcal D_{N,p}$, and thus on
	$\mathcal D_{N,p}$, which is connected.
\end{proof}

\subsection{The contraction condition for an arbitrary tail}

\begin{corollary}[Arbitrary columns]
	\label{cor:analytic}
	Fix $N\ge1$ and a complex sequence $(s_x)_{x\ge0}$.
	Let $\mathcal D_{N,\infty}$ be the set of $u\in\mathbb C^N$
	with
	\begin{equation}
		\label{eq:an-infinite-domain}
		1-s_xu_i\ne0\quad(1\le i\le N,\ x\ge0),
		\qquad
		\limsup_{x\to\infty}\max_{1\le i\le N}
		|\phi_{s_x}(u_i)|<1.
	\end{equation}
	Then $\mathcal D_{N,\infty}$ is open. For $(q;q)_N\ne0$, the
	identity \eqref{eq:four} holds on $\mathcal D_{N,\infty}$, with
	absolute local uniform convergence in $u$, $q$,
	$\zeta$, $\delta$, $\varepsilon$; both sides are
	extended by continuity to their removable singularities.
	Neither distinctness of the $u_i$ nor boundedness of
	$(s_x)$ is assumed.
\end{corollary}
\begin{proof}
	Fix a point $u^\circ\in\mathcal D_{N,\infty}$. For some
	$\ell\ge1$ and $0<r<1$, the ratios in
	\eqref{eq:an-infinite-domain} at $u^\circ$ are bounded
	by $r$ for $x\ge\ell$; in particular, $u^\circ_i\ne\pm1$.
	For $c=s_x$ with $x\ge\ell$, $v_0=u^\circ_i$ and
	$z=\phi_c(v_0)$, we have
	\begin{equation}
		\label{eq:an-normalize}
		\phi_c(v)=\frac{v-v_0+(1-v_0v)z}{1-v_0v+(v-v_0)z},\qquad
		\frac1{1-cv}=\frac{1-v\ssp\phi_c(v)}{1-v^2},\qquad
		\frac{c}{1-cv}=\frac{v-\phi_c(v)}{1-v^2}.
	\end{equation}
	The first denominator at $v=v_0$ is $1-v_0^2\ne0$. By
	compactness of the disc $|z|\le r$, there is a
	neighborhood of $u^\circ$ such that, for $u$ in it and
	$x\ge\ell$, all ratios
	$|\phi_{s_x}(u_i)|$ are bounded by some
	$\varrho<1$ and all denominators $1-s_xu_i$ are
	bounded away from zero. Shrink it to
	avoid the finitely many poles from the columns $x<\ell$.
	Thus, $\mathcal D_{N,\infty}$ is open.

	Each weight of multiplicity $m$ is a polynomial in its
	column parameter of degree at most $m$, with coefficients
	locally bounded when $(q;q)_N\ne0$. For $x\ge\ell$, the
	last two identities in \eqref{eq:an-normalize} bound this
	polynomial after multiplication by the $m$ factors
	$(1-s_xu_i)^{-1}$ which \eqref{eq:F} attaches to this
	column: in each monomial, pair every factor $s_x$ with a
	different one of these $m$ factors. For the finitely many
	columns $x<\ell$, the product is bounded because the
	neighborhood avoids the poles. Since at most $N$
	columns are occupied, \eqref{eq:F} gives
	\eqref{eq:an-majorant} for the weighted summands, with
	the same torus argument at the diagonals.

	For $p\ge\ell$, let $\mathcal S^{(p)}$ be the left side
	of \eqref{eq:four} with $s_x$ replaced by $s_p$ for all
	$x\ge p$, and let $\mathcal S$ be the left side for
	$(s_x)$. The preceding bounds hold uniformly in $p$. By
	\Cref{prop:analytic}, the sums $\mathcal S^{(p)}$ all
	equal the same right side, which depends on the column
	parameters only through $s_0$. The terms of
	$\mathcal S^{(p)}$ with $\lambda_1<p$ agree with those of
	$\mathcal S$. Therefore, locally,
	\begin{equation}
		\label{eq:an-tail}
		|\mathcal S^{(p)}-\mathcal S|
		\le 2C\sum_{n\ge p}(n+1)^N\varrho^n
		\longrightarrow0.
	\end{equation}
	This completes the proof.
\end{proof}

\bibliographystyle{alpha}
\bibliography{bib}

\medskip

\noindent
\textsc{L. Petrov\\ University of Virginia\\ Charlottesville, VA, USA}

\noindent
E-mail: \texttt{lenia.petrov@gmail.com}

\end{document}